\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Sy}{\mathcal S}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Lie}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\pa}{\partial}
\newcommand{\eps}{\varepsilon}

\newcommand{\G}{\widetilde g}
\newcommand{\HH}{\mathcal H}

\newcommand{\KK}{\mathcal K}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={When Do Interacting Matter Fields Determine a Common Spacetime Metric?},pdfsubject={Massive scalar probes, common invisible variations and metric reconstruction},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries When Do Interacting Matter Fields Determine\\[.15em] a Common Spacetime Metric?}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Two interacting scalar fields can conserve energy and momentum
while measuring different spacetime metrics. We ask when a
specified response to ten local controls forces those metrics
to agree. At each homogeneous setting the first free field
supplies compact control changes to which it is insensitive.
For a smooth mixed potential vanishing on both field axes,
zero variation of the coupled action on all local solutions at
one nonzero coupling recovers a common metric and classifies
the volume densities. One generator direction per
setting suffices when it varies by an explicit rule. Four fixed
directions are optimal. These tests use shrinking supports and
a neighborhood of settings. The volume is unique except at equal
masses with a homogeneous quartic potential. If an unknown
quadratic self-interaction can absorb the second mass coefficient,
one coupling leaves an exact conformal ambiguity. Two strengths
remove it. We also give a weak-coupling alternative and prove a
sharp eight-transfer bound for its free rank test at calibration
with unequal masses and nonzero second metric derivative.
No field equation for the controls is assumed.
\end{abstract}

\section{Introduction}
Suppose two probes agree on which changes of a laboratory setting
leave their actions stationary. Must they measure the same spacetime
metric? Consider a symmetric matrix $g$ close to the Minkowski matrix
$\eta$ and two massive scalar fields with the usual metric actions for
\begin{equation}\label{eq:counter}
                         g_1=g,\qquad g_2=2g-\eta .
\end{equation}
At a constant setting every compact displacement $X$ of the first
probe gives the change $\delta g=\Lie_Xg$. For the second probe
the very same change of the controls is a displacement by
$2g_2^{-1}gX$. Each field separately does zero work on this change.
The second displacement can be twice the first even at the setting
where the metrics agree.

What can detect this difference? A potential that samples both
fields at the same event can compare their displacements. We ask
which changes still do zero work in the presence of that potential.
We give two ways to answer the question. In the first, we compare
the two free responses and then use a weak coupling. In the second,
we select invisible changes of the first free probe and test
them at a fixed nonzero coupling. This test is a local conservation
law for a specified control response. Its inverse direction is the
main question of this paper.

Theorem~\ref{thm:steer} uses just one generator direction per
setting, chosen from the first metric by \eqref{eq:rule}.
The displacement part singles out a four-dimensional subspace
of controls. Lie brackets on the space of settings supply the
other six directions. If the generator directions have to remain fixed
throughout the experiment, four are necessary and sufficient.
These are counts of vector directions. Each test still uses a
sequence of scales and a family of solutions.

\paragraph{What is measured.}
The kinetic terms depend on ten local controls with no prescribed
transformation law. For an action density $\mathcal L(g,\phi,\pa\phi)$
we call $\int D_g\mathcal L[h]\,\dd^4x$ the \emph{work}. We hold
the fields fixed at a solution and vary the controls by $h$.
The experiment assumes access to this signed response for many
solutions at the same $h$. An energy measurement at two times
alone need not determine it.

There are two issues. First, do the two matter laws determine the
same metric? Second, what determines the volume density in the
action? In four dimensions the second answer depends on the degree
of the potential when the masses coincide. Write $d=\sqrt{|\det g|}$
and let $U$ be the mixed potential calibrated at the reference
setting. Theorem~\ref{thm:main} gives these alternatives.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Masses and potential & Both mass densities & Potential density\\\midrule
Distinct masses, any $U$ & $d$ & $d\,U$\\
Equal masses, $U$ not homogeneous quartic & $d$ & $d\,U$\\
Equal masses, homogeneous quartic $U$ & $d e^F$ & $d e^{2F}U$\\\bottomrule
\end{tabular}
\end{center}
Here $F$ is any smooth function of the controls, zero at calibration.
Both kinetic matrices are the corresponding mass density times
$g^{-1}$. Even in the last row the two metrics agree. The table
assumes a genuine mixed potential and the experiments specified
below. A nonzero coupling by itself does not imply these conclusions.

There is an important difference between sampling a kernel and
having a compact perturbation invisible to every solution. Four
such common perturbations with independent Fourier values at just
one transfer stay independent on a dense set, by analyticity of a
nonzero minor. The free rank condition then holds everywhere on
the common spacelike region by continuity of the wave tests.
The finite designs use only the kernels at the sampled transfers.

\paragraph{Origins and extensions.}
The starting point is the two-probe argument of
\cite[Vol.~14, S10, \S\S558--562, P680--P683]{RD}. There the two
metric maps are local charts, the masses are distinct, an open set
of transfers is used, and the interaction is a single mixed quartic.
We include the argument from the mass shell, replace the open
transfer test by finite designs and allow the second response to be
singular. We treat smooth mixed potentials, including potentials flat
at the origin of field space, and classify the equal-mass exception.
The finite-direction obstruction, error estimates and multi-species
extension concern the present inverse problem. The geometric work
test starting at \S563 of \cite{RD} is a separate assumption.

\paragraph{Related work.}
Drummond's two-metric theory \cite[Sec.~7, Eqs.~(129)--(135)]{Drum}
permits distinct kinetic metrics with a quartic interaction. D\"ull
et al.\ \cite[Sec.~V.B]{DSSW} consider two Klein--Gordon metrics
in gravitational closure. Lower-order couplings leave the principal
tensor unchanged. Here the potential enters through its response
to a displacement. The loss of separate translation symmetries
under a product interaction is familiar from Ward identities
\cite[Eqs.~(2.2)--(2.4)]{ACK}. We use this mechanism to test
an unknown relative displacement.

Hertzberg, Litterer and Sandora
\cite[Eqs.~(89)--(98)]{HLS} study two interacting scalars with
different propagation speeds and distinguish translation
conservation from the symmetry required of a gravitational source.
Here no spin-two mediator is assumed. We prescribe which response
is measured and recover its dependence on the controls, including
the mass and potential densities.

In a generally covariant theory metric variation gives the Hilbert
stress tensor \cite[Theorem~4.2]{FR}. With background fields one
must distinguish the resulting current from a conserved Noether
current \cite[Eqs.~(93)--(95)]{GOT}. The inverse Noether
correspondence \cite[Theorem~2]{Anco} concerns classes of currents
and symmetries. Current improvements are discussed in \cite{KNS}.
We fix the response by differentiating the actual action. The
problem is to classify its coefficients when a projection of
\eqref{eq:ward} vanishes on solutions. We do not postulate
covariance under a common displacement.

Universality from long-distance dynamics \cite{Wett},
soft-graviton arguments \cite{Weinberg,HS} and consistency of
deformations of several massless spin-two fields \cite{BDGH}
involve dynamical hypotheses absent here. We infer a relation
between matter coefficients on a prescribed control space.

For the classical Klein--Gordon field, the stress tensor pairs
metric perturbations with the infinitesimal relative Cauchy
evolution \cite[Sec.~3]{FV}, in the framework of \cite{BFV}.
The standard equation-of-motion identity for infinitesimal field
redefinitions \cite[Sec.~3]{CPV} underlies our change of fields.
The converse question here is which compact changes give zero
pairing against \emph{every} solution.

Tensor light ray transforms have a natural gauge of symmetrized
derivatives and metric multiples \cite{LOSU,FIO}. Our massive
plane waves give a further scalar constraint. Related conformal
metric and potential changes preserve suitable boundary data
\cite[Sec.~2.2]{SY}. Lassas, Uhlmann and Wang
\cite[Theorems~1.2--1.3 and Sec.~1.4]{LUW} identify a conformal
obstruction for a cubic equation in four dimensions. Our quartic
action also yields a cubic equation. Here we determine precisely
which density corrections survive for two massive fields measured
by local work. Boundary data and a remote source-to-solution map
are not assumed.

The interpolation in Section~\ref{sec:nine} is a symmetric quadratic
inverse eigenvalue problem \cite{CKLX,LDC}. We need a structured case
in which each eigenvalue is the squared Lorentzian length of its
prescribed eigenvector. We connect failure of that interpolation
to exact ambiguities of the matter coefficient derivatives.

\section{Experiments and main theorem}\label{sec:tests}
\subsection{Two quadratic actions}

Write $\Sy=\operatorname{Sym}^2((\R^4)^*)$ and
$\eta=\diag(-1,1,1,1)$. Let $z$ range over a neighborhood of $z_0$
in $\R^{10}$. For real fields $\phi_1,\phi_2$ take
\begin{equation}\label{eq:action}
 S_a=-\frac12\int_{\R^4}\!
 \left(A_a^{\mu\nu}(z)\pa_\mu\phi_a\pa_\nu\phi_a+
           m_a^2 B_a(z)\phi_a^2\right)\dd^4x,\qquad m_a>0 .
\end{equation}
The matrices $A_a$ are symmetric. All coefficients are smooth,
$B_a>0$, $A_a(z_0)=\eta^{-1}$ and $B_a(z_0)=1$. Define
\begin{equation}\label{eq:metric}
 g_a=(A_a/B_a)^{-1},\qquad
 d_a=\sqrt{|\det g_a|},\qquad F_a=\log(B_a/d_a).
\end{equation}
Only $D_zg_1(z_0)$ is required to be invertible. Use $g=g_1$
as the control chart on a small connected open set about $\eta$.
Set $\G=g_2$, $d=d_1$ and write $D$ for differentiation in this
chart. Both matrices are Lorentzian with a common spacelike
initial hyperplane. All conclusions are local near calibration.
We may shrink the open set throughout.

A control change is now $h\in C_c^\infty(\R^4,\Sy)$, with changes
$h_1=h$ and $h_2=D\G[h]$. At a constant background the equations
are $(\Box_a-m_a^2)\phi_a=0$, where
$\Box_a=g_a^{\mu\nu}\pa_\mu\pa_\nu$ and $g_a^{\mu\nu}$ denotes the
inverse matrix. We call $h$ \emph{invisible} if each control
variation $\delta_h S_a$ at fixed field vanishes for every free
solution of that species. Only the variations of the integrals are
used. They are finite on smooth solutions because $h$ has compact
support. We allow polarization and complex linear combinations of
real experiments. Plane waves can be realized on the required
compact region by cutting off their Cauchy data sufficiently far away.

\subsection{Free measurements at a transfer}\label{sec:freeprotocol}

At a covector $q$ spacelike for both metrics, pair two solutions
$e^{-\ii k\cdot x}$ and $e^{\ii k'\cdot x}$ with $k-k'=q$ on the
same mass shell. The polarized variation is linear in
$\widehat h(q)=\int e^{-\ii q\cdot x}h(x)\dd^4x$. Denote by
$\KK_a(q)\subset\Sy_{\C}$ the kernel of all these linear forms for
probe $a$, expressed in the first control chart. Here
$\Sy_\C$ is the complexification of $\Sy$. Any one Fourier value
can be prescribed by a complex compact change. Define the free
test at $q$ by
\begin{equation}\label{eq:test}
          \dim_{\C}\big(\KK_1(q)\cap\KK_2(q)\big)\ \geq\ 4 .
\end{equation}
It is enough to know the rank of a stacked matrix. This test allows
different changes at different transfers. Before the classification
we do not assume that a vector in this kernel comes from a change
invisible at all transfers.

Choose six covectors $q_1,\ldots,q_6$ spacelike at $\eta$ such that
any four are independent and their six squared lengths are distinct.
For example use the first six rows of \eqref{eq:design}. Take
\begin{equation}\label{eq:six}
              q_i,\ 2q_i,\qquad 1\leq i\leq 6 .
\end{equation}
Test \eqref{eq:test} at these transfers at every constant setting
in a small neighborhood. Section~\ref{sec:nine} reduces the count
to eight. Each transfer uses six polarized pairs per probe with
known dispersion. The number of settings is unrestricted.

\subsection{The interaction experiment}\label{sec:mixedprotocol}

Use a smooth potential density $V$ without derivatives and consider
\begin{equation}\label{eq:potential}
 S_\eps=S_1+S_2-\eps\int V(g,\phi_1,\phi_2)\dd^4x .
\end{equation}
Write $u=(u_1,u_2)$ for independent field values and
$V_a=\pa V/\pa u_a$. We isolate a mixed potential by requiring
\begin{equation}\label{eq:axes}
 V(g,u_1,0)=V(g,0,u_2)=0,\qquad U(u)=V(\eta,u)\not\equiv0 .
\end{equation}
We assume the interaction being tested consists of this mixed
part alone. Only the first protocol requires varying its strength.

For each common invisible $h$ and arbitrary free Cauchy data require
\begin{equation}\label{eq:persist}
 \left.\frac{\dd}{\dd\eps}\right|_0
       (\delta_h S_\eps)[\phi_{1,\eps},\phi_{2,\eps}]=0 .
\end{equation}
The outer derivative includes the changes of the fields solving
the coupled equations with the same initial data. It suffices to
solve their forced linearized equations on a slab containing the
support of $h$. Thus \eqref{eq:persist} uses no global existence
assumption for an interacting theory. We refer to it as
\emph{persistence}. Requiring zero work for the direct variation of
$V$ alone would test a different quantity.

There is a second experiment. Fix one $\kappa\ne0$. At each
constant setting take any control change invisible to the first
free probe. Require
\begin{equation}\label{eq:exact}
       (\delta_h S_\kappa)[\phi_1,\phi_2]=0
  \qquad\text{on all local solutions of the coupled equations}.
\end{equation}
Use any coordinate ball containing $\operatorname{supp}h$ in its
interior. We allow arbitrarily small balls and arbitrary smooth
local Cauchy data. The test uses all amplitudes at fixed coupling.

\clearpage
\begin{theorem}[Common metric and volume densities]\label{thm:main}
Under \eqref{eq:action}--\eqref{eq:metric} and \eqref{eq:axes},
the following assertions are equivalent locally about calibration.
\begin{enumerate}
\item The free tests \eqref{eq:test} at \eqref{eq:six} hold and
common invisible changes satisfy \eqref{eq:persist}.
\item The test \eqref{eq:exact} holds at one fixed nonzero
coupling, without a joint free rank assumption.
\item The coefficients take the form
\begin{equation}\label{eq:answer}
 \boxed{\quad g_1=g_2=g,\qquad B_1=B_2=d e^F,\qquad
        V(g,u)=d\,U(e^{F/2}u).\quad}
\end{equation}
Here $F(\eta)=0$ and $F$ vanishes identically unless $m_1=m_2$
and $U$ is a homogeneous polynomial of degree four. In that
exceptional case any smooth $F$ with the stated calibration is
allowed. In all cases $A_a=B_a g^{-1}$.
\end{enumerate}
Under these conditions \eqref{eq:exact} holds at every coupling
on every ball where the solutions exist.
\end{theorem}

Sections~\ref{sec:shell}--\ref{sec:equal} prove the two-stage
result. Theorem~\ref{thm:steer} in Section~\ref{sec:one} proves
the fixed-coupling result directly, with a weaker assumption on
the interaction. Section~\ref{sec:limits} gives sharpness and the
exact ambiguity when an unknown quadratic self-interaction is
allowed. Sections~\ref{sec:quant}--\ref{sec:local} treat error
bounds, transfer designs and a separate varying-background
converse. Appendix~\ref{app:one} checks the fixed-coupling
argument independently in the mixed case.

\section{What a free massive field can miss}\label{sec:shell}
\subsection{The kernel at one transfer}

For covectors write $q\odot b=qb^t+bq^t$,
$E_q=\{q\odot b:b\in(\R^4)^*\}$ and
$\HH_q(G)=E_q+\R G$ for a Lorentzian form $G$. We complexify
these spaces when needed. They have dimensions four and five.
In this section $G$ is one probe's metric, $H$ its variation and
$\tau$ the variation of $\log(B/\sqrt{|\det G|})$. The superscript
$\sharp$ raises an index using $G^{-1}$.

\begin{lemma}[Mass shell]\label{lem:shell}
At a spacelike transfer $q$ put $s=G^{-1}(q,q)$. The conditions
on the Fourier values $H,\tau$ from all polarized pairs are precisely
\begin{equation}\label{eq:shell}
 H=P+\alpha G,\quad P\in E_q,\qquad (2m^2-s)\alpha=s\tau .
\end{equation}
Six suitably chosen pairs suffice.
\end{lemma}
\begin{proof}
Set $k=w+q/2$, $k'=w-q/2$, where
$G^{-1}(w,q)=0$ and $G^{-1}(w,w)=-m^2-s/4$. The two waves lie
on the required shell. Differentiating $A=BG^{-1}$ and the mass
coefficient in \eqref{eq:action} gives, up to a nonzero factor,
\begin{equation}\label{eq:wave}
 -H(k^\sharp,k'^\sharp)
       -\tfrac s2\big(\tau+\tfrac12\tr(G^{-1}H)\big)=0 .
\end{equation}
Consequently $H(w^\sharp,w^\sharp)$ is constant on a timelike
hyperboloid in $\ker q$. By homogeneity the restriction of $H$ is a
multiple of $G$ on an open cone there, hence on the whole hyperplane.
The kernel of restriction is $E_q$, as seen in a basis starting
with $q$. Substitution cancels the $P$ terms and gives the stated
scalar equation, with all steps reversible.

On this hyperboloid the constant term in \eqref{eq:wave} can be
written as a multiple of $G(w^\sharp,w^\sharp)$. Thus the test
evaluates a homogeneous quadratic form in three variables.
Timelike rank-one squares span its six-dimensional dual, again by
polynomiality. Select six independent squares and scale their vectors
to the hyperboloid. For instance, in an orthonormal frame one may
use $(1,x,y)$ with $(x,y)=(0,0),(\pm a,0),(0,\pm a),(a,a)$ and
$0<a<1/\sqrt2$. The six values interpolate all quadratic polynomials
of degree at most two in $x,y$.
\end{proof}

\subsection{Compact invisible changes}

An algebraic kernel at one transfer and a single compact perturbation
invisible to every solution need not be identified by definition.
For constant backgrounds the following lemma connects them.
Write $\Box=G^{\mu\nu}\pa_\mu\pa_\nu$.

\begin{lemma}[Compact compensation]\label{lem:compact}
A smooth compact pair $(H,\tau)$ is invisible to this species if and
only if there are a compact vector field $X$ and scalar $\alpha$ with
\begin{equation}\label{eq:compact}
 H=\Lie_X G+\alpha G,\qquad 2m^2\alpha=-\Box(\alpha+\tau).
\end{equation}
The field variation
\begin{equation}\label{eq:comp}
        K\phi=X^\mu\pa_\mu\phi-\tfrac12(\alpha+\tau)\phi
\end{equation}
then cancels the control variation of the integrated free action for
every smooth field.
\end{lemma}

\begin{proof}
Let $R'(H)=\pa^\mu\pa^\nu H_{\mu\nu}-\Box\tr(G^{-1}H)$.
On the spacelike cone \eqref{eq:shell} gives
$\widehat{R'}=3s\widehat\alpha$. Hence define a compact scalar
directly in position space by
\[
        \alpha=\frac{R'(H)/3-\Box\tau}{2m^2}.
\]
Its Fourier transform agrees with the coefficient in
\eqref{eq:shell}. The scalar equation in \eqref{eq:compact} and the
vanishing of the linearized Riemann tensor of $J=H-\alpha G$ hold
on that cone in Fourier space. They extend to all frequencies by
real analyticity of the transforms of compactly supported functions.

For completeness put
$\Gamma_{ijk}=(\pa_i J_{jk}+\pa_j J_{ik}-\pa_k J_{ij})/2$.
Zero linearized curvature says $\pa_l\Gamma_{ijk}=\pa_i\Gamma_{ljk}$.
Integrate once on $\R^4$, then use symmetry in $i,j$ to integrate
again. This gives $\Gamma_{ijk}=\pa_i\pa_j X_k$ for some covector
field. The difference $J_{ij}-\pa_i X_j-\pa_j X_i$ is constant
because $\pa_i J_{jk}=\Gamma_{ijk}+\Gamma_{ikj}$. Absorb it into a
linear part of $X$. Outside a large ball the field is affine with
skew derivative, since there $\Gamma=J=0$ and the exterior is
connected. Subtract that global affine Killing field and raise the
index. If the changes are supported in a given ball, take a
slightly smaller concentric ball still containing their supports.
Its exterior is connected, so $X$ can be supported in the given
ball as well.

For the converse, the joint displacement of $G$ and $\phi$ contributes
a divergence. For the remaining change, the relative variations of
the kinetic and mass coefficients are $\alpha+\tau$ and
$2\alpha+\tau$. The multiplication part of \eqref{eq:comp} cancels
the kinetic variation. Integrating the cross term by parts leaves,
inside the integral with factor $-B/2$,
\[
       \big(m^2\alpha+\tfrac12\Box(\alpha+\tau)\big)\phi^2 .
\]
This vanishes. On a solution the field variation alone integrates to
zero, proving invisibility.
\end{proof}

\begin{corollary}\label{cor:generate}
Suppose $\tau=f[H]$ for a fixed linear functional $f$ on $\Sy$.
Put $a=2m^2$ and $\ell=1+f[G]$. For every compact vector field $Y$
the following formulas give invisible changes.
\begin{align}
 J&=\Lie_YG,\qquad X=(a+\ell\Box)Y,\qquad
 \alpha=-\Box f[J],\label{eq:generate}\\
 H&=(a+\ell\Box)J-G\Box f[J],\qquad
 \alpha+\tau=a f[J].\nonumber
\end{align}
Their Fourier values span a four-plane at every spacelike $q$
with $a-\ell s\ne0$.
\end{corollary}
\begin{proof}
The formulas give \eqref{eq:compact} by substitution. At $q$ the
values of $\widehat J$ span $E_q$, since a compact bump times a
phase yields arbitrary $\widehat Y(q)$. Projection along $G$ onto
$E_q$ multiplies $\widehat J$ by $a-\ell s$.
\end{proof}

\section{A finite classification of the free actions}\label{sec:free}
\subsection{The alternatives}

\begin{theorem}[Free classification]\label{thm:free}
The tests \eqref{eq:test} at \eqref{eq:six} hold throughout a
neighborhood if and only if the following description holds locally.
There is one real constant $c$ with
\begin{equation}\label{eq:affine}
                       \G=cg+(1-c)\eta .
\end{equation}
The possible logarithmic volume corrections in \eqref{eq:metric} are
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Case & $F_1$ & $F_2$\\\midrule
$c=0$ & arbitrary & $0$\\
$c=1$, $m_1=m_2$ & arbitrary & $F_1$\\
All other cases & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}
Arbitrary functions are smooth and vanish at $\eta$. In each case
the free test then holds at \emph{every} common spacelike transfer.
\end{theorem}

The first row is a probe with constant coefficients. It would be
lost by assuming both metric maps invertible. Negative slopes in
\eqref{eq:affine} cause no signature problem near calibration.

\subsection{Linear maps preserving the measured directions}

Use the notation $E_i=E_{q_i}$, $P_{ij}=q_i\odot q_j$.
We identify a symmetric form with its quadratic polynomial on
vectors. Membership in $E_i$ means divisibility by $q_i$.

\begin{lemma}[Six directions]\label{lem:six}
Let any four of six covectors be independent and let $G$ be
Lorentzian. If $L:\Sy\to\Sy$ satisfies
$L E_i\subset E_i+\R G$ for the six directions, then
\begin{equation}\label{eq:preserver}
                 L=\lambda\Id+G\otimes l
\end{equation}
for some scalar $\lambda$ and linear functional $l$.
If $LE_i\subset E_i$ then $l=0$. Three distinct spaces $E_i+\R G$
among the six intersect in $\R G$.
\end{lemma}
\begin{proof}
The restriction of $G$ to a two-plane cannot vanish identically,
since a Lorentzian form has maximal totally null dimension one.
Restricting to $\ker q_i\cap\ker q_j$ shows that a member of both
$E_i+\R G$ and $E_j+\R G$ has the same $G$ coefficient in each.
Their intersection is therefore $\Span(G,P_{ij})$. Three such
spaces intersect in $\R G$ by divisibility.

Modulo $\R G$, $L$ on $E_i$ defines an endomorphism of $E_i$ since
$E_i\cap\R G=0$. Each of the other five covectors gives an eigenline
$\R P_{ij}$ for this endomorphism. Any four form a basis, and the
fifth has no zero coordinate in that basis. The endomorphism is
scalar. Comparing on $P_{ij}$ makes the scalars the same for all $i$.
The $E_i$ span $\Sy$, proving the assertion.
\end{proof}

We will also use the fact that the ten $P_{ij}$ with
$1\le i<j\le5$ form a basis. In the basis given by the first four
covectors, the first six off-diagonal products are independent.
The four products with $q_5$ supply all four diagonal entries.

\subsection{Two scales on each ray}\label{sec:two}
Fix a setting. In the first control chart use the abbreviations
\[
 L=D\G,\quad f=DF_1,\quad j=DF_2,\qquad
 a=2m_1^2,\quad b=2m_2^2,\quad
 s_i=g^{-1}[q_i],\quad t_i=\G^{-1}[q_i],
\]
where $G^{-1}[q]=q^tG^{-1}q$. After shrinking the patch the
products $s_i t_i$ are pairwise distinct. At transfer $\sqrt r\,q_i$
write
\[
 D_i(r)=a-rs_i(1+f[g]),\qquad
 T_i(r)P=D_i(r)P+rs_i f[P]g,\qquad P\in E_i .
\]
By Lemma~\ref{lem:shell} the first kernel in $E_i+\R g$ is
specified by $D_i(r)\alpha=rs_i f[P]$ for $h=P+\alpha g$.
It has dimension four unless $D_i(r)=0$ and $f|_{E_i}=0$, when
it has dimension five. In that exceptional case $T_i(r)=0$ on
$E_i$. Consequently at either tested scale
\begin{equation}\label{eq:incl}
                 T_i(r)E_i\subset \KK_2(\sqrt r\,q_i).
\end{equation}
Indeed, in the four-dimensional case the whole first kernel
is common by \eqref{eq:test}. This argument never divides by a
potentially zero denominator.

If $f$ is nonzero on $E_i$, the first kernels at $r=1,4$ are
distinct hyperplanes in $E_i+\R g$. Their defining rows are
independent because $a>0$. Both are common, so
$L(E_i+\R g)\subset E_i+\R\G$. If $f$ vanishes on $E_i$, at least
one of the two scales has first kernel exactly $E_i$. Thus
$LE_i\subset E_i+\R\G$ in every case. By Lemma~\ref{lem:six},
\begin{equation}\label{eq:L}
                          L=\lambda\Id+\G\otimes l .
\end{equation}
The value of $l$ is determined next by comparing the scale
dependence of the two mass equations.

\paragraph{When $f\ne0$.}
The set of $q$ such that $f[q\odot y]=0$ for all $y$ is a proper
linear subspace. Hence at least three of the six rays have
$f|_{E_i}\ne0$. Their intersections give $Lg=\delta\G$.
Substitution of $T_i(r)P$ in the second probe's scalar equation gives
\begin{equation}\label{eq:poly}
 D_i(r)\big((b-rt_i)l[P]-rt_i j[P]\big)
       +rs_i\big((b-rt_i)\delta-rt_i j[g]\big) f[P]=0 .
\end{equation}
The constant coefficient in $r$ is $ab\,l[P]$ and the quadratic
coefficient is $s_i t_i K[P]$ with
\[
              K=(1+f[g])(l+j)-(\delta+j[g])f .
\]
Since the polynomial has roots $1,4$, we have
$ab\,l[P]=4s_i t_i K[P]$. Use $P=P_{ij}$ and interchange $i,j$.
Distinctness of the products and the ten-element basis above give
$l=K=0$. The linear coefficient now says
\begin{equation}\label{eq:linear}
                a t_i j[P]=b s_i\delta f[P]\qquad(P\in E_i).
\end{equation}
If $\lambda=0$ then $\delta=0$ and $j=0$. Otherwise
$\lambda g=\delta\G$, so $\G=\mu g$ with $\mu=\lambda/\delta>0$.
Equation~\eqref{eq:linear} gives $j=(b/a)\lambda f$.
Using $K=0$ yields $\delta=(b/a)\lambda$ and $\mu=a/b$.

\paragraph{When $f=0$.}
For each $r=1,4$, distinctness of the $s_i$ leaves at most one
ray with $rs_i=a$. At least four rays are regular at both scales.
For every $P\in E_i$ on any of those rays, the second probe gives
$(b-rt_i)l[P]=rt_i j[P]$ at both scales. Subtraction and $b>0$
give $l[P]=j[P]=0$. Those four $E_i$ span $\Sy$, so $l=j=0$.

\paragraph{Integration and converse.}
We have $D\G=\lambda\Id$ everywhere. Commuting mixed derivatives
in the ten independent entries of $g$ makes $\lambda$ constant.
Indeed $\pa_j\lambda=\pa_j\pa_i\G_i=\pa_i\pa_j\G_i=0$ for
$i\ne j$ in any linear coordinates on $\Sy$. Calibration gives
\eqref{eq:affine} with $c=\lambda$. For $c\ne0$ the open set
where $f\ne0$ satisfies $\G=(a/b)g$. If that set is nonempty,
comparison with \eqref{eq:affine} on an open set gives $c=1$ and
$a=b$. Then $j=f$. For $c=0$ we found $j=0$ throughout. Integrating
and using $F_a(\eta)=0$ proves all the necessary assertions.

Conversely for the uncorrected densities every $P\in E_q$ is common.
For identical probes the kernels coincide and have dimension at
least four. For $c=0$ the second probe is insensitive to every
change. This completes the proof of Theorem~\ref{thm:free}.
\hfill$\square$

\subsection{What the direction count means}
\begin{proposition}\label{prop:five}
No choice of at most five fixed rays, even with all scales on each
ray, forces \eqref{eq:affine} by the free test.
\end{proposition}
\begin{proof}
For five covectors in general position the endomorphisms preserving
the five $E_i$ are exactly those diagonal in the basis $P_{ij}$.
Each $E_i$ is spanned by its four incident basis vectors. Thus the
space of such maps has dimension ten. At special configurations
the dimension cannot decrease. Indeed $L(E_q)\subset E_q$ is expressed
by the vanishing of the restriction of $L(q\odot y)$ to $\ker q$
for basis covectors $y$. Evaluating on the spanning vectors
$q_i e_j-q_j e_i$ of that hyperplane gives polynomial rows in the
components of $q$. Maximal rank is attained on a dense open set.
For a shorter list add rays.

Choose an invertible nonscalar preserving map $L$ near the identity
and put $\G=\eta+L(g-\eta)$, $F_1=F_2=0$. On a sufficiently small
patch both metrics are Lorentzian and the chosen rays remain
spacelike. Every $E_i$ lies in both kernels at every scale. This
violates the proposed scalar conclusion.
\end{proof}

The lower bound concerns fixed rays for the free experiment. It is
not a bound on protocols that combine free and mixed observations.
The assumption of a neighborhood of settings is also substantive.
Any finite set of settings misses a smooth perturbation supported
in a small disjoint open ball. Even to change the germ at $\eta$,
one can perturb by a smooth function vanishing to second order
there and supported away from the other sampled settings.

\section{How interactions compare the two displacements}\label{sec:mix}

\subsection{The work identity}
For the moment assume the classification in Theorem~\ref{thm:free}.
Every change invisible to the first probe is then common. For
ordinary metric volumes this follows from \eqref{eq:disp} below.
In the other two cases the second action is constant in the controls
or has the same coefficients and mass as the first.

Take compensators $K_i$ from Lemma~\ref{lem:compact}, with $K_2=0$
for a constant second probe. Write
\begin{equation}\label{eq:work}
 \mathcal W(h,\phi)=\int\left(DV[h]+\sum_{i=1}^2
                        V_i K_i\phi_i\right)\dd^4x .
\end{equation}
On a solution of the coupled equations the integrated field
variation vanishes. Adding it to the work cancels the two free
actions off shell. Consequently
\[
             (\delta_h S_\eps)[\phi]=-\eps\mathcal W(h,\phi).
\]
The left side of \eqref{eq:persist} is therefore $-\mathcal W$
on free solutions, independently of how their first derivatives
in the coupling are chosen. The test \eqref{eq:exact} gives the
same vanishing condition on coupled solutions. We can treat the
two cases together by requiring $\mathcal W=0$ on
\begin{equation}\label{eq:semi}
 \Box_i\phi_i=M_i(\phi),\qquad
 M_i(u)=m_i^2u_i+\zeta V_i(g,u)/B_i,\qquad \zeta=0\ \text{or}\ \kappa .
\end{equation}

We record the local solution facts used here. Cut off the Cauchy
data outside the region of dependence of a small ball. On a common
time slice use $H^k(\R^3)\times H^{k-1}(\R^3)$ for each field,
$k\ge5$. The two constant-coefficient wave propagators are bounded
on bounded time intervals by the energy estimate. The smooth
nonlinear term maps bounded $H^k$ balls locally Lipschitzly into
$H^{k-1}$ by Sobolev multiplication and $V_i(g,0)=0$.
The Duhamel integral therefore gives a contraction for short time,
with smooth dependence on the data and coupling by differentiation
of the fixed point equation. Higher regularity follows by
differentiation and the same energy estimate. By iteration about
zero, sufficiently small data give solutions on any prescribed
finite slab. These arguments also work about a given free solution
on a fixed slab for sufficiently small coupling.

For \eqref{eq:persist}, even allowing an adjustment $h+\eps h'$ independent of the
fields gives the same criterion if one requires zero work for all
data. Indeed the extra term is the sum of two one-species quadratic
works. It vanishes by testing the axes separately, since the mixed
work in \eqref{eq:work} vanishes on both axes. This observation uses
\eqref{eq:axes} and linearity of the compensators in the fields.

\subsection{The case of the metric volume densities}

First suppose $F_1=F_2=0$. For any compact $X$ take
\begin{equation}\label{eq:disp}
 h=\Lie_Xg,\qquad X_1=X,\qquad
 X_2=TX,\qquad T=c\G^{-1}g .
\end{equation}
Since $\G$ is constant in spacetime, $\Lie_{TX}\G=c\Lie_Xg$.
This includes $c=0$. Conversely every common invisible $h$ is
of this form. Indeed \eqref{eq:compact} for the first probe gives
$(2m_1^2+\Box_1)\alpha=0$, so compactness forces $\alpha=0$
by the Fourier transform.

Represent a linear functional $D W$ on symmetric matrices by the
symmetric contravariant matrix with $D W[h]=(D W)^{\mu\nu}h_{\mu\nu}$.
Set $T_1=I$, $T_2=T$ and define the matrices
\begin{equation}\label{eq:R}
                R_a= V_a T_a - 2(D V_a)g .
\end{equation}
Integration by parts in \eqref{eq:work} gives
\[
         \int\sum_{a=1}^2 \pa_\mu\phi_a\,
                    (R_a)^\mu{}_\nu X^\nu\,\dd^4x=0.
\]
Arbitrary compact $X$ yields a pointwise identity. At a point the
values and first derivatives of both fields in \eqref{eq:semi} can be
chosen independently by smooth compact Cauchy data. In particular
we can vary one gradient at a time at fixed $u$. We obtain
$R_1=R_2=0$ for all $g,u$, and these conditions suffice.

\begin{proposition}[Comparison by a mixed potential]\label{prop:volume}
In the case $F_1=F_2=0$, either work test is equivalent to $c=1$ and
$V=dU$.
\end{proposition}
\begin{proof}
Since $2D\log d_a=T_a g^{-1}$, the equations $R_a=0$ give
\[
             D(V_a/d_a)=0,\qquad V_a(g,u)=d_a U_a(u).
\]
Commutation of the two field derivatives gives
$(d_1-d_2)U_{12}=0$. If $U_{12}$ vanished identically, integration
from the axes would give $U=0$. Hence $d_1=d_2$ throughout the
patch. At $\eta$ their logarithmic derivatives are
$\tr(\eta^{-1}h)/2$ and $c\tr(\eta^{-1}h)/2$, so $c=1$.
Integrate in $u$ using the axes to get $V=dU$. Conversely
the integrand in \eqref{eq:work} is then $\pa_\mu(X^\mu V)$.
\end{proof}

\subsection{A direct quartic measurement}\label{sec:read}
Still assuming metric volumes, consider the first-order test for
$V=C(g)u_1^2u_2^2$ with $C(\eta)>0$. Polarize separately
in the two fields. At $\eta$ divide the work functional in
\eqref{eq:work} by $C(\eta)$ and denote the result by
$\mathcal W(F,G)$ for products $F,G$ of free waves in species one
and two, respectively. Use normalized polarization, so that the
polarization of $\phi^2$ is the ordinary product. Thus
\[
 \mathcal W(F,G)=\int\big(D\log C[h]\,FG+
          X^\mu(\pa_\mu F)G+cF X^\mu\pa_\mu G\big)\dd^4x .
\]
For any fixed spacelike $k$, take $F=\cos(k\cdot x)$ and
$G=\sin(k\cdot x)$. Each is in the real span of products in
\emph{either} species by the mass shell construction of
Lemma~\ref{lem:shell}. Choose $X$ with $k\cdot\int X\,\dd^4x=1$.
The antisymmetric difference gives
\begin{equation}\label{eq:read}
 \boxed{\mathcal W(F,G)-\mathcal W(G,F)=c-1 .}
\end{equation}
Indeed the unknown derivative of $C$ cancels and
$F\pa G-G\pa F=k$. The two polarized quantities can each involve
several preparations. They suffice to measure the slope in the
metric volume case. A single setting cannot fix the function $C$
on a neighborhood.

For instance \eqref{eq:counter} with $C=\sqrt{d_1d_2}$ passes
every free test but gives the difference $1$. With $c=1$ and
$C=d\exp(\tr(g-\eta))$ the difference is zero while the volume
test fails. These examples separate the two inferences.

\subsection{A check with homogeneous oscillations}\label{sec:ode}

There is a way to see the contribution of the changing solutions
directly. Use $V=\sqrt{d_1d_2}\,\phi_1^2\phi_2^2$ at calibration
and $X^0=\psi(t)\zeta(\mathbf x)$, $X^i=0$, where both factors
are smooth and compactly supported and $\int\zeta\,\dd^3x=1$.
On the region of the test use spatially homogeneous solutions.
Write $F_i=\phi_i^2$ temporarily and
$E_i=(\dot\phi_i^2+m_i^2\phi_i^2)/2$. At fixed field
the work is exactly
\[
   -\int \dot\psi\,
       \big(E_1+cE_2+\eps(1+c)F_1F_2/2\big)\dd t .
\]
The spatial derivatives of $\zeta$ couple to zero spatial gradients.
The two coupled oscillators satisfy
$\dot E_1=-\eps\dot F_1 F_2$ and
$\dot E_2=-\eps F_1\dot F_2$. Integrating by parts before taking
the first derivative in $\eps$ thus gives
\begin{equation}\label{eq:osc}
   \left.\frac{\dd}{\dd\eps}\right|_0\delta_h S_\eps
      =\frac{c-1}{2}\int\psi\,
             (\dot F_1 F_2-F_1\dot F_2)\dd t
\end{equation}
with the products on the right now evaluated at zero coupling.
For $m_1=1$, $m_2=2$, $\phi_1=\cos t$, $\phi_2=\cos(2t)$,
the expression in parentheses is $1+\sqrt2/4$ at $t=\pi/8$.
A nonnegative nonzero bump near this time distinguishes every
$c\ne1$. Keeping only the explicit $\eps$ term in the work would
generally give a spurious signal even at $c=1$.

\subsection{Six preparations for a general mixed potential}\label{sec:sixwork}

Allow all the free families, including a constant second probe.
At $\eta$ the equations \eqref{eq:semi} have the same spatial
rotations and reflections for both fields. The derivative $DV$
need not have any such symmetry. Rotating the fields alone will
eliminate all its components.

\begin{proposition}[A signed measurement of the slope]\label{prop:sixwork}
Assume the classification of Theorem~\ref{thm:free}. At calibration
put $f=DF_1$. There is a Lorentz frame and a real matrix $C$,
depending only on $f$, with $\Delta=C^{12}-C^{21}\ne0$ and the
following property. For a compact smooth $\psi$ radial in the
$(1,2)$-plane set
\[
       X^\rho=C^{\nu\rho}\pa_\nu\psi,\qquad h=\Lie_X\eta .
\]
This change is invisible to both free fields. Let $\mathcal D$
consist of the three rotations by multiples of $2\pi/3$ in that
plane and their products with a reflection in one axis, fixing
coordinates $0,3$. Set $\phi_R(x)=\phi(Rx)$. Then
\begin{equation}\label{eq:sixwork}
 \frac16\sum_{R\in\mathcal D}\det(R)\mathcal W(h,\phi_R)
  =-\frac{\Delta(c-1)}{2}\int\psi\,U_{12}(\phi)
       \big(\pa_1\phi_1\pa_2\phi_2-\pa_2\phi_1\pa_1\phi_2\big)\dd^4x .
\end{equation}
One can choose a local solution and $\psi$ so that the integral is
nonzero. Either vanishing work test therefore forces $c=1$.
\end{proposition}

\begin{proof}
Write $M^\mu{}_\rho=2f^{\mu\nu}\eta_{\nu\rho}$. We want
$CM^t$ skew so that $f[h]=0$, and $C$ nonsymmetric.
If $M$ is singular take $C=pe^t$ with $0\ne e\in\ker M$
and $p$ independent of $e$. Otherwise set $C=J M^{-t}$ for
skew $J$. If every such $C$ were symmetric we would have
$MJ+JM^t=0$ for every skew $J$. The elementary skew matrices
in the $(i,j)$-planes force $M_{ki}=0$ for $k\notin\{i,j\}$
and $M_{ii}+M_{jj}=0$ for $i\ne j$. This would give $M=0$.
The skew part of $C$ cannot vanish on the open set of covector
pairs with positive definite Lorentz Gram matrix. Orthonormalize
a pair on which it is nonzero to obtain the stated frame, treating
$C$ as a contravariant tensor. At calibration the two logarithmic
corrections have zero variation along $h$ by the free classification.
The compensating displacements are $X,cX$.

Integrating the $DV$ term by parts gives
\[
 \mathcal W=\int X^\rho\left(
 U_1\pa_\rho\phi_1+c U_2\pa_\rho\phi_2
     -2\eta_{\mu\rho}\pa_\lambda(DV)^{\lambda\mu}\right)\dd^4x .
\]
Move the derivative of $\psi$ to the bracket. For each scalar
component of $DV$ this leaves a symmetric Hessian in the two
differentiation indices. For the other terms the relevant matrix is
$A_{\nu\rho}=\pa_\nu(U_1\pa_\rho\phi_1+cU_2\pa_\rho\phi_2)$.
After the change of variable $y=Rx$, each such matrix is replaced by
$R^t A R$ with $\psi$ unchanged. The labels of the components of
$DV$ stay fixed. Averaging the three rotations kills the cross
blocks and retains only a scalar and a skew part on the plane.
Subtracting the reflected average and halving leaves just the skew
part there, with entry $(A_{12}-A_{21})/2$. Thus every Hessian
drops out. Differentiating $U_i$ now gives \eqref{eq:sixwork}.

Choose $u$ with $U_{12}(u)\ne0$, which exists by \eqref{eq:axes}.
At the center of a small ball prescribe this value and gradients
with nonzero displayed determinant. A nonnegative nonzero radial
bump sufficiently near the center preserves its sign and that of
$U_{12}$. All six solutions are defined on a common smaller ball.
\end{proof}

For calibrated $U$ and known local fields write $I$ for the integral
in \eqref{eq:sixwork}. An error at most $\delta$ in each normalized
work gives an error at most $2\delta/|\Delta I|$ in $c$, with
the calibration held exact. For the fixed-coupling test the
normalization is $-\delta_h S_\kappa/\kappa$. One can measure $f$
from the normalized left side of \eqref{eq:wave} on $P\in E_i$,
where it equals $-s_i f[P]/2$. Products $q_i\odot q_j$ from five
directions in general position span $\Sy$. Rank decisions alone
do not supply these amplitudes. The selection of a field value
can also matter. A smooth mixed potential can vanish on all the
bounded field ranges of finitely many predetermined local
preparations and be nonzero elsewhere.

\section{The remaining volume freedom}\label{sec:equal}

Proposition~\ref{prop:sixwork} forces $c=1$.
For distinct masses Proposition~\ref{prop:volume} finishes the
argument. For equal masses we need to test the common correction
$F$ without assuming any expansion of $U$ near zero.

\subsection{Independent derivatives at a point}
For a constant metric, the value $u_a$, the gradient and the
symmetric Hessian of each field in \eqref{eq:semi} can be chosen arbitrarily
subject to the one relation
$g_a^{\mu\nu}\pa_\mu\pa_\nu\phi_a=M_a(u)$. Indeed the spatial
derivatives through order two of the initial field and through
order one of its normal time data prescribe all but the second
time derivative in coordinates adapted to the initial hyperplane.
Multiplication by a cutoff preserves those data locally. The
equation fixes the missing derivative.

When the two metrics coincide write $\Box=\Box_1=\Box_2$.
For a smooth symmetric matrix function $B=B(u)$ the chain rule gives
\begin{equation}\label{eq:chain}
 \Box B=\sum_{i,j} B_{ij}\pa_\lambda\phi_i\pa^\lambda\phi_j
              +\sum_i B_i M_i(\phi) .
\end{equation}
Here subscripts on $B$ denote field derivatives. In
$\pa_\mu\Box B^{\mu\nu}$ the only terms depending on Hessians are
\begin{equation}\label{eq:hess}
     2\sum_{i,j} B_{ij}^{\mu\nu}
                   (\pa_\mu\pa_\lambda\phi_i)\pa^\lambda\phi_j .
\end{equation}
In particular, if the divergence is required to be independent of
the Hessians, vary the $i$th Hessian by a trace-free matrix while
keeping a single nonzero gradient, that of field $j$. The trace-free
matrices include an invertible one, for example
$\diag(3,1,1,1)$ in a Lorentz frame. Varying the gradient proves
$B_{ij}=0$. These arguments apply at every field value.

\subsection{Equal masses and the quartic exception}

Now $c=1$, $m_1=m_2=m$ and $F_1=F_2=F$. Denote
\[
 a=2m^2,\quad f=DF,\quad \ell=1+f[g],\quad
 W=V/d,\qquad \mathcal E W=u_1W_1+u_2W_2 .
\]
The two variations in Lemma~\ref{lem:compact} use the same $X,\alpha$,
with $\tau=f[h]$. Since $D\log d[h]=\pa_\mu X^\mu+2\alpha$,
removing the divergence and dividing \eqref{eq:work} by $d$
leaves the integral of
\begin{equation}\label{eq:conformal}
       DW[h]+2\alpha W-\tfrac12(\alpha+\tau)\mathcal E W .
\end{equation}
For the changes \eqref{eq:generate} this becomes
$a A[J]+B[\Box J]$, with
\begin{equation}\label{eq:AB}
 A=DW-\tfrac12(\mathcal E W) f,\qquad
 B=\ell DW-\big(DW[g]+2W\big) f .
\end{equation}
Integration against arbitrary $Y$ gives
$\pa_\mu(a A^{\mu\nu}+\Box B^{\mu\nu})=0$. By \eqref{eq:hess},
all $B_{ij}$ vanish. Thus $B$ is affine in the two field values
and is zero on the axes, so $B=0$. Independent gradients give
$A_1=A_2=0$, hence $A=0$.

To integrate $A=0$, hold $y$ fixed and differentiate
$W(g,e^{-F(g)/2}y)$ in $g$. Its derivative vanishes, so
\[
                    W(g,u)=U(e^{F(g)/2}u).
\]
Substitution in $B=0$ gives
$(\mathcal E W-4W)f=0$. If $F$ is nonconstant, $f\ne0$ at
some setting and the field rescaling is onto. It follows that
$\mathcal E U=4U$. Along every ray this means
$U(ru)=r^4U(u)$ for $r>0$. Differentiating four times at $r=0$
shows that $U$ equals its homogeneous fourth Taylor polynomial.

Conversely for an arbitrary common invisible change, use
Lemma~\ref{lem:compact} in \eqref{eq:conformal}. The equation
$A=0$ reduces that integrand to
$\alpha(2W-\mathcal E W/2)$. It vanishes in the quartic case.
If $F=0$, compactness gives $\alpha=0$. Thus the coefficients
in \eqref{eq:answer} give zero work in both tests, even at every
coupling where solutions exist. These arguments prove
(i)$\Rightarrow$(iii)$\Rightarrow$(i),(ii) of
Theorem~\ref{thm:main}. They also prove (ii)$\Rightarrow$(iii)
once the free classification is established from (ii) alone.

\begin{example}[A surviving change of volume]\label{ex:quartic}
Fix $F(g)=\sigma(g_{11}-1)$ with $\sigma\ne0$ and spatial index
$1$. For equal masses the two actions with $B_a=d e^F$,
$A_a=B_a g^{-1}$ and $V=d e^{2F}u_1^2u_2^2$ pass every test.
A second potential whose calibrated value is $u_1^2u_2^4$ removes
this freedom, even if its dependence on the controls is unknown.
The exponent four comes from the trace of $\alpha g$ in four
dimensions and the rescaling in \eqref{eq:comp}. The free
equations here have a positive mass.
\end{example}

\section{A fixed coupling and a local conservation law}\label{sec:one}

We now give a direct proof of the fixed-coupling implication.
Is zero work just the conservation law from translation invariance?
How many directions of the generator $Y$ in \eqref{eq:generate}
must be tested? We first identify the precise current being tested.

\subsection{The response selected by the first probe}\label{sec:four}

At a constant setting put $a=2m_1^2$, $f=DF_1$, $\ell=1+f[g]$
and $\Box=\Box_g$. Write $h(Y)$ for \eqref{eq:generate} with
$G=g$. Thus $J=\Lie_Yg$, $X=(a+\ell\Box)Y$ and
\[
 h(Y)=aJ+\ell\Box J-g\Box f[J],\qquad
 K_1\phi_1=X\cdot\pa\phi_1-\tfrac a2 f[J]\phi_1 .
\]
Represent the derivative of the \emph{total} Lagrangian density
$\mathcal L_\kappa$ with respect to the controls by the symmetric
matrix $\mathcal R=D_g\mathcal L_\kappa$. Define
\begin{equation}\label{eq:ward}
 \mathcal T^{\mu\nu}=(a+\ell\Box)\mathcal R^{\mu\nu}
                  -f^{\mu\nu}\Box(\mathcal R[g]),\qquad
 b_\rho=-2g_{\rho\nu}\pa_\mu\mathcal T^{\mu\nu}.
\end{equation}
Fix a real $\chi\in C_c^\infty(\R^4)$ of integral one. Write
$\chi_r(x)=r^{-4}\chi(x/r)$ and fix any sequence $r_n\downarrow0$.
A direction $e=e(g)$ can depend on the homogeneous setting. It
is constant in spacetime. Our one-direction condition is
\begin{equation}\label{eq:steer}
 \lim_{n\to\infty}(\delta_{h(e\chi_{r_n})}S_\kappa)[\phi]=0
 \quad\text{for every coupled solution germ at the origin.}
\end{equation}
Only solution germs on balls containing the supports for all
large $n$ are needed. The variation uses the direction chosen at
the setting. It never differentiates the rule $e(g)$. To implement
this construction in the original controls one needs $m_1$,
$g_1(z)$, $D_zg_1$ and $f$ at the setting, using
$\delta z=(D_zg_1)^{-1}h$. The second metric and the potential
do not enter the choice of the test.

\begin{lemma}[What localization measures]\label{lem:ward}
At a given setting \eqref{eq:steer} is equivalent to
$e^\rho b_\rho=0$ on every local solution, or equivalently to
zero work for $h(e\psi)$ with every compact scalar $\psi$ in the
solution domain. For four basis directions it is equivalent to
$\pa_\mu\mathcal T^{\mu\nu}=0$ on all local solutions.
\end{lemma}
\begin{proof}
At fixed fields, integration by parts gives
\[
     \delta_{h(Y)}S_\kappa=\int\mathcal T[J]\,\dd^4x
                       =\int Y^\rho b_\rho\,\dd^4x .
\]
The limit gives $e^\rho b_\rho(0)$. Translate a solution germ to
the origin to obtain the identity at every point. The converse
follows from the same integral.
\end{proof}

Ordinary translation invariance at each constant setting gives
the canonical mixed-index current
\[
  \Theta^\mu{}_\rho=
       \sum_i\frac{\pa\mathcal L_\kappa}{\pa(\pa_\mu\phi_i)}
                           \pa_\rho\phi_i
                   -\delta^\mu_\rho\mathcal L_\kappa .
\]
Its divergence vanishes on solutions for \emph{all} the models here,
including \eqref{eq:counter} with $V=d\,u_1^2u_2^2$.
At calibration in that example $R_2=U_2 I$ in \eqref{eq:R}.
Choosing a nonzero $U_2$, a vanishing first gradient and a nonzero
second gradient gives a nonzero work for a suitable displacement.
The control response knows how the action changes between
settings. It is not determined by translations within one setting.

If $f=0$ at a setting, the full first-probe test
\eqref{eq:exact} there is equivalent to
$\pa_\mu\mathcal R^{\mu\nu}=0$ by Lemma~\ref{lem:compact}.
The four generated tests directly give only
$(a+\Box)\pa_\mu\mathcal R^{\mu\nu}=0$. Canceling the wave
operator on arbitrary local functions would be invalid. The
inverse argument below uses the range of solution data instead.

\paragraph{A finite-scale error bound.}
The limit in \eqref{eq:steer} has a cost. Suppose $\chi$ is even
and supported in the unit ball. For a fixed solution let
$b_e=e^\rho b_\rho$ and assume
$\|\nabla^2 b_e\|_{\rm op}\le M$ there in Euclidean coordinates.
Define $h_1=a\Lie_{e\chi}g$ and
$h_3=\ell\Box_g\Lie_{e\chi}g-g\Box_g f[\Lie_{e\chi}g]$.
If a measured work $w_r$ has absolute error at most
$\varepsilon\|h(e\chi_r)\|_{L^1}$, then for $0<r\le1$
\begin{equation}\label{eq:scaleerror}
 |w_r-b_e(0)|\le
   \frac{M r^2}{2}\int |x|^2|\chi(x)|\,\dd^4x+
  \varepsilon\big(r^{-1}\|h_1\|_{L^1}+r^{-3}\|h_3\|_{L^1}\big).
\end{equation}
Indeed the exact work is the average of $b_e(rx)$ against
$\chi(x)$, and the linear Taylor term integrates to zero.
The two terms of the generator scale with one and three
derivatives respectively. The assumed noise model holds, for
example, under a uniform Frobenius error $\varepsilon$ in the
control response density. In fixed units $r=\varepsilon^{1/5}$
gives an $O(\varepsilon^{2/5})$ bound for this scalar residual
as $\varepsilon\downarrow0$. This does not control the inverse
map from noisy residuals to metric coefficients.

\subsection{One direction that depends on the setting}

For a smooth nonzero vector $e(g)$ define a subspace of the
ten-dimensional tangent space of controls by
\[
     \mathcal D_g=\{\mathcal J(\xi)=\xi\odot ge(g):
                                        \xi\in(\R^4)^*\}.
\]
We require that local vector fields in $\mathcal D$ and their
first Lie brackets span the tangent space near calibration.
These brackets are taken on the control space. The condition
can be implemented without knowing the second probe.

\begin{lemma}[An explicit direction]\label{lem:bracket}
Let $e_0,\ldots,e_3$ be the coordinate basis and write
$x=g^{-1}-\eta^{-1}$. The rule
\begin{equation}\label{eq:rule}
         e(g)=e_0+x^{00}e_3+x^{01}e_2+x^{03}e_1
\end{equation}
satisfies the spanning condition. It is timelike near calibration.
\end{lemma}
\begin{proof}
In the $x$ chart, $Dg^{-1}[H]=-g^{-1}Hg^{-1}$, so the
distribution is spanned by $Z_0=e\odot e_0/2$ and
$Z_i=e\odot e_i$ for $1\le i\le3$, here using symmetric products
of vectors. At $x=0$ the four derivatives $De[Z_i]$ are
$e_3,e_2,0,e_1$ in that order. Modulo the four fields, the three
brackets $[Z_0,Z_i]$ give $e_3\odot e_i$, $1\le i\le3$.
The other three, in order $12,13,23$, give
\[
      e_2\odot e_2,\qquad e_2\odot e_3-e_1\odot e_1,\qquad
                                     -e_1\odot e_2 .
\]
These six classes span the spatial symmetric block. Full rank and
the timelike property persist by continuity.
\end{proof}

Two elementary consequences will be used. If $DH$ vanishes on
$\mathcal D$ for a smooth scalar function $H$, it also vanishes
on all the brackets, so $H$ is constant. More generally, if a
vector-valued $Z$ satisfies $Z_i Z=C_i Z$ in a local frame of
$\mathcal D$ with smooth matrix coefficients, then
$[Z_i,Z_j]Z=(Z_i C_j-Z_j C_i+C_j C_i-C_i C_j)Z$.
Choose a basis from the fields and brackets. Every coordinate
derivative of $Z$ is thus a smooth linear function of $Z$.
Uniqueness for linear ordinary differential equations along paths
propagates $Z=0$ from calibration.

\subsection{Reconstruction from one direction per setting}

For this result write $u=\phi_1$, $v=\phi_2$ and $G=\G$.
We allow self-interactions. Replace \eqref{eq:axes} by
\begin{equation}\label{eq:vac}
 \begin{gathered}
    V(g,0,0)=V_u(g,0,0)=V_v(g,0,0)=V_{vv}(g,0,0)=0,\\
                     U_{uv}\not\equiv0,\qquad U=V(\eta,\cdot).
 \end{gathered}
\end{equation}
The last zero in the first line separates the second mass coefficient
from the interaction. We will quantify exactly what is lost without
this normalization. No such restriction is placed on $V_{uu}$.

For example $V=d(u^3+u^2v^2+v^6)$ satisfies \eqref{eq:vac}
but neither field axis is identically zero. The test can be
applied directly to the full interaction in this example.

\newpage
\begin{theorem}[One direction per setting]\label{thm:steer}
Under \eqref{eq:action}--\eqref{eq:metric} and \eqref{eq:vac},
fix $\kappa\ne0$ and any smooth direction rule satisfying the
spanning condition of Lemma~\ref{lem:bracket}. The following are
equivalent near calibration.
\begin{enumerate}
\item Condition \eqref{eq:steer} holds at every setting for this
one rule.
\item Every change invisible to the first free probe satisfies
\eqref{eq:exact}.
\item The coefficients have the form \eqref{eq:answer}, with
the same restriction on $F$ as in Theorem~\ref{thm:main}.
\end{enumerate}
In the first condition, at each setting and each field value it
suffices to use any nonempty open set of the freely prescribable
Cauchy derivatives through order four.
\end{theorem}

Condition (iii) implies (ii) by the common compensation calculation
in Sections~\ref{sec:mix} and \ref{sec:equal}, which for this
direction of implication uses only the asserted form of the
coefficients. Condition (ii) implies (i) by Corollary~\ref{cor:generate}.
We prove (i) implies (iii) in the next steps. The central step is
the differential identity
\begin{equation}\label{eq:horizontal}
          DG[\mathcal J(\xi)]=\xi\odot Ge\qquad\text{for every }\xi.
\end{equation}
It says the two metrics respond to the same infinitesimal
displacement in the tested direction. We must derive it before
we can use the brackets.

\paragraph{Cauchy derivatives and their weights.}
At a point the independent derivatives of order $j$ are the
spatial derivatives of order $j$ and the spatial derivatives of
the time derivative of order $j-1$, separately for each field.
Give each weight $j$. For fixed $u,v$, the local identity
$e^\rho b_\rho=0$ is a polynomial in these variables through
order four and weight at most five. Indeed the highest derivatives
come from three differentiations of products of two first
derivatives. Solve the semilinear equations for the two pure
second time derivatives and differentiate recursively. The
principal terms preserve the weight. A differentiated function
of $u,v$ replacing two derivatives lowers the weight by two.
The recursion terminates by decreasing the number of time
derivatives. The independent data are realized by cutoff
polynomials on a common initial slice. Consequently vanishing on
an open set of these derivatives gives the whole identity.
At the top weight the equations can be replaced by the independent
massless equations for the derivative data. Equivalently multiply
each independent derivative of order $j$ by $R^j$ and extract the
highest coefficient in $R$. Field values are held fixed.

\paragraph{A kinetic calculation.}
For a symmetric form $H$ write
\[
 \mathcal P_G(H)=\tfrac12\tr(G^{-1}H)G^{-1}-G^{-1}HG^{-1}.
\]
If a linear function $N$ of covectors with values in $\Sy$
satisfies
\begin{equation}\label{eq:kinetic}
 \int\mathcal P_G(N(\dd\psi))(\dd v,\dd v)\,\dd^4x=0
\end{equation}
for all compact $\psi$ and massless $G$-waves $v$, then
$N(\xi)=\xi\odot Gz$ for one vector $z$. The same holds with
$\dd\Box_g\psi$ in place of $\dd\psi$. To see this, polarize
the massless waves as in Lemma~\ref{lem:shell}. Its proof works
at $m=0$ for spacelike transfer $\xi$, since the midpoint still
has strictly negative squared length. The scalar equation at
$\tau=0$ forces $\alpha=0$. The optional wave operator contributes
the nonzero factor $-g^{-1}[\xi]$ on an open set. Thus
$N(\xi)\in E_\xi$ on an open set, hence for all nonzero $\xi$
by the polynomial restriction test of Proposition~\ref{prop:five}.
The linear function $N_{ii}(\xi)$ vanishes on $\xi_i=0$, so it
is $2\xi_i w_i$ for some constants $w_i$. When all components
of $\xi$ are nonzero, these diagonal entries determine the factor
in $\xi\odot w$. Linearity gives the claim with $z=G^{-1}w$.

\paragraph{Eliminating the highest derivatives.}
Set $j=DF_2$ and introduce
\[
  M[H]=DG[H]+G j[H],\qquad
  p(\xi)=f[\mathcal J(\xi)],\qquad
  \Omega=\tfrac12m_2^2 B_2 v^2+\kappa V .
\]
The dimension four identity $\mathcal P_G(G)=G^{-1}$ gives
$DA_2[H]=B_2\mathcal P_G(M[H])$.
Take $Y=e\psi$, so $J=\mathcal J(\dd\psi)$. By
Lemma~\ref{lem:ward} all compact $\psi$ are available. Add the
first compensator $K_1u$ to the control variation. The resulting
negative work on solutions is the integral of
\begin{equation}\label{eq:res}
 \tfrac12 B_2\mathcal P_G(M[h(Y)])(\dd v,\dd v)
                   +D\Omega[h(Y)]+\kappa V_u K_1u .
\end{equation}
After moving derivatives off $\psi$, the only term of weight
five comes from the first summand with
\[
         N(\xi)=\ell M[\mathcal J(\xi)]-M[g]p(\xi)
\]
applied to $\dd\Box_g\psi$. Its top-weight identity holds at
every point of every massless $G$-wave by the preceding Cauchy
argument. Integrating this identity back against $\psi$ gives
\eqref{eq:kinetic} with the optional wave operator. Therefore
\begin{equation}\label{eq:high}
       \ell M[\mathcal J(\xi)]-M[g]p(\xi)=\xi\odot Gz .
\end{equation}
No division by $\ell$ is involved.

\paragraph{Settings where the metrics are not proportional.}
Use the vector $z$ of \eqref{eq:high}. Add a second field
variation $(\Box\psi)z\cdot\pa v$. Its kinetic part cancels the
part of \eqref{eq:res} associated with \eqref{eq:high} by the
displacement identity at constant $G$. Its potential part
contributes $\Omega_v(\Box\psi)z\cdot\pa v$. Introduce vectors
$A,D_0$ by specifying their pairings with $\xi$,
\[
 \begin{split}
 A\cdot\xi&=D\Omega[\mathcal J(\xi)]-\tfrac{\kappa}2 uV_u p(\xi),\\
 D_0\cdot\xi&=\ell D\Omega[\mathcal J(\xi)]-D\Omega[g]p(\xi),\\
 C_1&=\ell\kappa V_u e-\pa_u D_0,\qquad
 C_2=\Omega_v z-\pa_v D_0 .
 \end{split}
\]
After one integration by parts in the $D_0$ term, the remaining
identity is
\begin{equation}\label{eq:low}
 \begin{split}
 0=\int\Big\{&\tfrac{aB_2}{2}\mathcal P_G(M[J])(\dd v,\dd v)
          +a A\cdot\pa\psi+a\kappa V_u(e\cdot\pa u)\psi\\
       &+ (C_1\cdot\pa u+C_2\cdot\pa v)\Box\psi\Big\}\dd^4x .
 \end{split}
\end{equation}

Move all derivatives off $\psi$. Only the $C_2$ term contains
third derivatives of $v$. Their variation with the lower
derivatives fixed is an arbitrary symmetric third tensor of zero
$G$-trace, by differentiating the equation for $v$. Thus
$(C_2\cdot\xi)g^{-1}[\xi]$ must be divisible by $G^{-1}[\xi]$.
Indeed the annihilator of the kernel of contraction is the image
of its transpose, multiplication by the trace quadratic.
The two rank-four quadrics are irreducible and nonproportional,
so $C_2=0$ at all field values. Next vary the trace-free Hessian
$H_u$ of $u$. The term $\pa\Box_g u$ involves only first
derivatives on solutions. All dependence on $H_u$ is through
\[
     2\sum_{i=1}^2(\pa_i C_1)^\mu (H_u)_{\mu\lambda}
                                       \pa^\lambda\phi_i ,
\]
where $\pa_i C_1$ denotes the field derivative. As in
\eqref{eq:hess} this implies both derivatives of $C_1$ vanish.
At the origin of field space $C_1=0$ by \eqref{eq:vac}, so the
last line of \eqref{eq:low} is gone.

Now the top weight is three. Apply \eqref{eq:kinetic} to get
$M[\mathcal J(\xi)]=\xi\odot Gy$ for a fixed $y$. Transport the
second field by $a\psi y$ to cancel this last kinetic term.
Independence of the first derivatives gives
\[
              \pa_u A=\kappa V_u e,\qquad \pa_v A=\Omega_v y .
\]
Commuting the two derivatives yields $\kappa V_{uv}(e-y)=0$.
Choose one field value where $U_{uv}\ne0$ and shrink the control
patch so that this derivative stays nonzero there. Hence $y=e$.
Differentiating the second identity once more in $v$ at the
origin and using $V_{vv}(g,0,0)=0$ gives
\[
              D\log B_2[\mathcal J(\xi)]=\xi\cdot e .
\]
On the other hand $\tfrac12\tr(G^{-1}M[H])=D\log B_2[H]+j[H]$
in four dimensions. Taking the trace gives $j[\mathcal J(\xi)]=0$
and proves \eqref{eq:horizontal} at these settings.

\paragraph{Open sets of proportional metrics.}
Here $G=\delta g$ for a smooth $\delta>0$. Put
\[
 F=F_1,\quad \epsilon=\delta e^{F_2-F},\quad
 H=e^F\epsilon,\quad q=D\log\epsilon,\quad r(\xi)=q[\mathcal J(\xi)] .
\]
Thus $A_2=\epsilon A_1$, $B_2=d H\delta$, and
$M[K]=\delta K+G(f+q)[K]$. In \eqref{eq:high} the part that
is a multiple of $G$ must vanish since $G\notin E_\xi$. Hence
\begin{equation}\label{eq:qr}
                       \ell r=q[g]p .
\end{equation}
Write the action at all settings in this open set using two
copies of the first free density, with the second multiplied by
$\epsilon$, and subtract $dW$ from the sum, where
\[
 W=\tfrac12 H(\delta m_2^2-m_1^2)v^2+\kappa V/d .
\]
In particular $\Box_g v=m_1^2 v+W_v/H$. Apply the first
compensator to both fields. The only extra free variation comes
from $\epsilon$. By \eqref{eq:qr}, $q[h(Y)]=a r(\dd\psi)$.
Removing the displacement divergence as in \eqref{eq:conformal},
the negative work divided by $d$ is the integral of
\begin{equation}\label{eq:propres}
 \tfrac a2 H r(\dd\psi)\big(g^{-1}[\dd v]+m_1^2v^2\big)
                   +a A'[J]+B'[\Box J],
\end{equation}
where $A'=DW-\tfrac12(\mathcal E W)f$ and
$B'=\ell DW-(DW[g]+2W)f$, as in \eqref{eq:AB}.

For fixed $\xi$ abbreviate $A'_\xi=A'[\mathcal J(\xi)]$,
$B'_\xi=B'[\mathcal J(\xi)]$. We claim
\begin{equation}\label{eq:ABp}
       B'_\xi=-\tfrac a4 H r(\xi)v^2,\qquad
       A'_\xi=\tfrac12 r(\xi)v W_v .
\end{equation}
Indeed move $\Box$ from $J$ to $B'$ and then integrate against
$\pa\psi$. In the resulting divergence the quadratic gradient
coefficients are the field Hessian of $B'_\xi$ plus
$a H r(\xi)/2$ in the $vv$ entry. Varying trace-free Hessians
as in \eqref{eq:hess} forces all these coefficients to vanish.
For clarity, write $B'_\xi=\xi_\mu B'^\mu$. For fixed indices
$i,j$ the varying term is twice the corrected coefficient vector
contracted with $(H_i)_{\mu\lambda}\pa^\lambda\phi_j$. An
invertible trace-free variation and arbitrary $\pa\phi_j$ test
every component of the vector. Both $B'_\xi$ and its first field
derivatives vanish at the origin by \eqref{eq:vac}. This proves
the first formula. Using
$\Box v^2=2g^{-1}[\dd v]+2v\Box v$ in \eqref{eq:propres} now
leaves the divergence of the vector paired with $\xi$ as
$a(A'_\xi-r(\xi)vW_v/2)$. Independent gradients and the zero
value at the origin give the second formula.

Take two $v$ derivatives of the second formula at the origin.
Since $W_{vv}(g,0,0)=H(\delta m_2^2-m_1^2)$ and
$D\log H[\mathcal J(\xi)]=p(\xi)+r(\xi)$, the result is
$H m_2^2 D\delta[\mathcal J(\xi)]=0$. This proves
\eqref{eq:horizontal} on the interior of the proportional set.

\paragraph{Propagation across settings and the volume.}
The proportional set is closed. Its interior together with its
complement is dense, so \eqref{eq:horizontal} holds everywhere.
For $Z=G-g$ it gives
\[
                DZ[\mathcal J(\xi)]=\xi\odot Ze .
\]
This is homogeneous and linear in $Z$. The bracket argument
following Lemma~\ref{lem:bracket} and $Z(\eta)=0$ give $G=g$
on a connected neighborhood.

We can now use the proportional calculation everywhere with
$\delta=1$, $H=e^{F_2}$ and $q=D(F_2-F_1)$. Put
$\Delta=m_2^2-m_1^2$. At the origin in field space the second
$v$ derivative of $B'_\xi$ is
\[
 H\Delta\{\ell(p+r)-(f[g]+q[g]+2)p\}(\xi)
           =-H\Delta p(\xi)=-\tfrac a2 H r(\xi)
\]
by \eqref{eq:qr} and \eqref{eq:ABp}. Thus
$r=(m_2^2/m_1^2-1)p$. The scalar bracket argument gives
$F_2=(m_2^2/m_1^2)F_1$ after calibration.
Substitution in \eqref{eq:qr} yields
$(m_2^2/m_1^2-1)p=0$ since $\ell-f[g]=1$.
For unequal masses both corrections vanish. In all cases they
agree and $q=0$.

It follows from $A'_\xi=0$ that for every fixed pair $y$ the
function $W(g,e^{-F/2}y)$ has zero derivative on $\mathcal D$.
It is constant by the bracket argument. Subtracting the known
quadratic term of $W$ gives \eqref{eq:answer}. If $F$ is
nonconstant, the masses are equal and $p\ne0$ at some setting.
Now $B'_\xi=0$ gives $(\mathcal E W-4W)p=0$ and the ray
argument of Section~\ref{sec:equal} gives a homogeneous quartic
$U$. This proves Theorem~\ref{thm:steer} and completes
Theorem~\ref{thm:main}.\hfill$\square$

\section{What the fixed-coupling experiment identifies}\label{sec:limits}

\subsection{Sharpness for fixed directions}

\begin{corollary}[Four fixed directions are optimal]\label{cor:four}
Under \eqref{eq:vac}, four fixed linearly independent directions
in \eqref{eq:steer} suffice. No fixed proper subspace of generator
directions suffices, even with arbitrary compact scalar profiles,
every coupling and ordinary metric volumes.
\end{corollary}
\begin{proof}
Linearity at each setting gives \eqref{eq:steer} for the direction
\eqref{eq:rule} from four basis directions. Conversely let
$E\subsetneq\R^4$ be fixed and choose a nonzero covector $n$
annihilating $E$. For a small nonzero constant $\sigma$ put
\begin{equation}\label{eq:miss}
 t(g)=g^{-1}[n]-\eta^{-1}[n],\qquad
 G=g+\sigma t(g)nn^t,\qquad B_i=d_i,\qquad V=d\,u^2v^2 .
\end{equation}
Both metrics are Lorentzian near calibration and both maps are
local charts for small $|\sigma|$. Take any compact $E$-valued
$Y$. Since $f=0$, $h(Y)=\Lie_Xg$ with $X=(a+\Box_g)Y$
also $E$-valued. Now
$Dt[\Lie_Xg]=-2(g^{-1}n)^\mu\pa_\mu(n\cdot X)=0$ and
$\Lie_X(nn^t)=0$. Therefore $DG[h]=\Lie_X G$. The same
displacement compensates both free actions and the interaction.
All these tests pass although $G\ne g$ arbitrarily near $\eta$.
\end{proof}

Even a direction whose values span $\R^4$ as $g$ varies can
fail. Let $w=\dd x^0$ be a fixed coordinate covector, set
$e(g)=g^{-1}w$ and take $G=c(g)g$ with
$c(g)=1+\sigma(g_{11}-1)$, $\sigma\ne0$. The values of $e$ fill
an open set near $-e_0$, since $g^{-1}$ is an open matrix
coordinate and $w$ selects one column. But $\mathcal D_g$ is
the constant space $E_w$, on which $Dc$ vanishes. With ordinary
metric volumes and $V=d\,u^2v^2$, the same displacement again
compensates both fields for the tested changes. It is the
variation of the subspaces $\mathcal D_g$ that the bracket
condition exploits.

One may also vary the direction within a single spacetime profile.
The normalization of the response then matters.

\begin{proposition}[One fixed vector profile with stronger scaling]\label{prop:shape}
Let $\pa_1$ be a spatial derivative on the common initial slice.
With the same $\chi$ as in \eqref{eq:steer} put
\[
     \Psi=\sum_{j=0}^3 e_j\pa_1^j\chi,\qquad
                  Y_r(x)=r^{-4}\Psi(x/r).
\]
At every homogeneous setting require
$\delta_{h(Y_{r_n})}S_\kappa=o(r_n^3)$ on each local solution.
Under \eqref{eq:vac} this too is equivalent to the conclusion of
Theorem~\ref{thm:steer}.
\end{proposition}
\begin{proof}
The work is
$\sum_{j=0}^3(-r)^j\int\chi_r\,\pa_1^j b_j\,\dd^4x$.
The limit yields $b_0=0$ at every point by translation. Discard
this identically zero term, divide by $r$, and repeat. We obtain
$\pa_1^j b_j=0$ on every local solution for each $j$.
On an initial slice with compact data, $b_j$ has compact support
by the local equations and \eqref{eq:vac}. Its restriction to
each coordinate line is a polynomial with compact support, hence
zero. Every solution germ can be matched on a smaller neighborhood
of the point by cutting off its data. Thus all four components
vanish, giving the conclusion by Corollary~\ref{cor:four}.
The converse is immediate from free invisibility.
\end{proof}

This version needs three extra powers of accuracy in $r$.
With only convergence to zero and the $r^{-4}$ normalization,
any fixed vector profile tests just its mean direction.

\subsection{How many local data must vary?}

At each fixed setting and field value the open-set condition in
Theorem~\ref{thm:steer} can even be replaced by finitely many
choices of derivative data. There are $2(j+1)^2$ independent
derivatives of weight $j$, counting both fields. All terms in
$e^\rho b_\rho$ have odd weight at most five since the equation
recursion lowers weight by even integers. Thus a sufficient
number of choices is
\[
 \sum_{k\in\{1,3,5\}}[t^k]\prod_{j=1}^4(1-t^j)^{-2(j+1)^2}
                          =8+296+6448=6752 .
\]
Indeed evaluations on any nonempty open set span the dual of
this polynomial space. Select a basis of evaluations, once and
for all, in the independent spatial and time data. This bound
is not claimed optimal. It counts local derivative assignments
at each field value, each tested in a limit.

Keeping the field values in a fixed bounded range cannot give a
general smooth-potential theorem. For example, take ordinary
volumes and $G=2g-\eta$, with a nonzero smooth mixed potential
supported away from that range and from the axes. Solution germs
whose values stay in the range see just the two free actions.
Likewise the limits above impose no bound on measurement errors
for shrinking supports. Even in \eqref{eq:steer}, $h(e\chi_r)$
can contain third derivatives with amplitude of order $r^{-7}$.

\subsection{An unknown quadratic self-interaction}

Keep $V(g,0,0)=V_u(g,0,0)=V_v(g,0,0)=0$ and
$U_{uv}\not\equiv0$. Drop $V_{vv}(g,0,0)=0$. Put
\[
 \gamma(g)=V_{vv}(g,0,0),\qquad \gamma_0=\gamma(\eta),
 \qquad m_*^2=m_2^2+\kappa\gamma_0>0 .
\]
Positivity here concerns the calibrated diagonal coefficient.
We do not require a positive coupled mass matrix.

\begin{theorem}[The exact ambiguity at one coupling]\label{thm:ambiguity}
At this fixed $\kappa\ne0$ each of \eqref{eq:exact} and the
single-direction test of Theorem~\ref{thm:steer} is equivalent to
the following form, with $B=d e^F$,
\begin{equation}\label{eq:ambiguity}
 \begin{split}
  &A_1=A_2=B g^{-1},\qquad B_1=B,\qquad B_2=\delta B,
                    \qquad \G=\delta g,\\
  &V(g,u,v)=d\,U(e^{F/2}u,e^{F/2}v)
                    +\frac{m_2^2 B}{2\kappa}(1-\delta)v^2 .
 \end{split}
\end{equation}
Here $\delta$ is any positive smooth function with
$\delta(\eta)=1$, and $F(\eta)=0$. The function $F$ vanishes
unless $m_1^2=m_*^2$ and $U-\gamma_0 v^2/2$ is homogeneous
quartic.
\end{theorem}
\begin{proof}
At the chosen coupling change the split of the action by setting
\[
   B_*=\frac{m_2^2 B_2+\kappa\gamma}{m_*^2},\qquad
   V_*=V-\tfrac12\gamma v^2 .
\]
Keep $A_2$ fixed. The new second mass is $m_*$ and $B_*$ equals
one at calibration and stays positive nearby. The whole action as
a function of fields and controls is identical, including its
control derivatives. The first free probe is unchanged. Apply
Theorem~\ref{thm:steer} to the new split to get $B_*=B$,
$A_2=B g^{-1}$ and the asserted restriction on $F$.
Writing $\delta=B_2/B$ and solving for $\gamma$ gives
\eqref{eq:ambiguity}. Substitution reverses the calculation.
\end{proof}

Thus one coupling still determines a common kinetic matrix and
a common cone. It cannot determine the split between the second
mass coefficient and the quadratic part of the interaction.
This obstruction survives even complete knowledge of the coupled
action at that strength. Independent measurement of the second
free action would be additional data.

\begin{corollary}[Two distinct strengths]\label{cor:two}
Keep the same $A_i,B_i,V$ at two distinct nonzero strengths with
positive calibrated second diagonal coefficients. If the test in
Theorem~\ref{thm:ambiguity} holds at both, then
\eqref{eq:answer} holds with its original restriction on $F$.
\end{corollary}
\begin{proof}
The functions $B,F,\delta,U$ in \eqref{eq:ambiguity} are fixed
by the original coefficients. Subtract the formulas for $V$ to
get $\delta=1$. If $F$ is nonconstant then
$m_1^2=m_2^2+\kappa\gamma_0$ at both strengths, hence
$\gamma_0=0$, $m_1=m_2$ and $U$ is homogeneous quartic.
\end{proof}

\subsection{What changes in the quartic case?}

For the exceptional branch of \eqref{eq:answer} put
$m=m_1=m_2$, $B=d e^F$, $\Phi=u^2+v^2$ and let $\mathcal R_0$
denote the derivative obtained by freezing $F$ at the setting.
With $\Lambda$ the derivative of the density with respect to $F$,
\[
 \mathcal R=\mathcal R_0+f\Lambda,\qquad
 \Lambda=-\tfrac B2\big(g^{-1}[\dd u]+g^{-1}[\dd v]+m^2\Phi\big)
            -2\kappa V=-\tfrac B4\Box_g\Phi
\]
on solutions, using Euler's identity for $V$. Direct contraction
gives $\mathcal R_0[g]=\Lambda-aB\Phi/4$. Substitution into
\eqref{eq:ward} yields
$\mathcal T=(a+\ell\Box_g)\mathcal R_0$ on solutions.
Thus the correction $f\Lambda$ need not be separately conserved.
At each constant setting the field normalization
$(u,v)\mapsto e^{F/2}(u,v)$ puts the action in ordinary metric
form. For varying settings this substitution introduces
derivatives of $F$. The equivalence is limited to the constant
background under discussion.

\section{Quantifying the relative displacement}\label{sec:quant}

\subsection{A sharp error bound for a mixed experiment}

Assume the exact free conclusion with $F_1=F_2=0$. The matrices
$R_a$ in \eqref{eq:R} can be read from the coefficients of the two
gradients after localization. For a rectangle
$Q=[x_-,x_+]\times[y_-,y_+]$ in the plane of field values let
$\Delta_Q V$ denote the alternating sum of its four corner values,
with positive sign at $(x_+,y_+)$ and $(x_-,y_-)$.
The following identity uses a counterclockwise boundary.

\begin{proposition}[A boundary measurement]\label{prop:bound}
At every setting,
\begin{equation}\label{eq:rect}
    \oint_{\pa Q}(R_1\,\dd u_1+R_2\,\dd u_2)
                       =\Delta_Q V\,(T-I).
\end{equation}
In particular at calibration, for $\Delta_Q U\ne0$,
\begin{equation}\label{eq:sharp}
 |c-1|\le
 \frac{\operatorname{perim}(Q)}{|\Delta_Q U|}
        \max_{a,\,u\in\pa Q}\|R_a(\eta,u)\|_{\rm op}.
\end{equation}
The constant one is sharp, also when both metric maps are invertible.
\end{proposition}
\begin{proof}
The contribution of $-2(D V_a)g$ integrates to zero as an exact
differential in $u$. The integrals of $V_1\,\dd u_1$ and
$V_2\,\dd u_2$ are $-\Delta_Q V$ and $\Delta_Q V$. Since
$T=cI$ at $\eta$, the triangle inequality gives \eqref{eq:sharp}.
For $Q=[-1,1]^2$ and $V=\sqrt{d_1d_2}\,u_1u_2$,
\[
 R_1(\eta,u)=\tfrac{1-c}2 u_2 I,\qquad
 R_2(\eta,u)=\tfrac{c-1}2 u_1 I .
\]
The perimeter is eight and the mixed difference is four. Equality
holds for every nonzero $c\ne1$.
\end{proof}

The estimate controls errors in the localized coefficients.
Extracting those coefficients from noisy integrated work would
require a separate bound on localization. Also
\[
  D(V_a/d_a)=-\frac{R_a g^{-1}}{2d_a}.
\]
For any smooth path $\Gamma$ from $\eta$ to $g$ and fixed $u$ this
gives
\[
 \left|\frac{V_a(g,u)}{d_a(g)}-U_a(u)\right|
 \le\int_\Gamma \frac{\|R_a g^{-1}\|_F}{2d_a}\,\|\dd g\|_F ,
\]
where $\|\cdot\|_F$ denotes Frobenius norm.

\subsection{Several species}

\begin{corollary}[Which probes must agree?]\label{cor:network}
Take $N\ge2$ probes of pairwise distinct positive masses with a
common calibration, and assume each metric map is a local chart.
Suppose each pair passes the free test, with the six-ray design
of \eqref{eq:six}. For selected pairs separately switch on a
potential satisfying \eqref{eq:axes} and impose persistence for
that pair. Make a graph with the species as vertices and the
tested interacting pairs as edges. Two species are forced to have
the same metric exactly when they lie in the same connected
component. A spanning tree suffices for one common metric, and
fewer than $N-1$ such pair tests cannot force it.
\end{corollary}
\begin{proof}
Relative to species one, $g_a=\eta+c_a(g_1-\eta)$,
$c_a\ne0$, $c_1=1$ and $B_a=d_a$ by Theorem~\ref{thm:free}.
Each edge forces its two slopes equal by Theorem~\ref{thm:main}.
Conversely choose distinct nonzero slopes on distinct components.
Every pair has the required affine relation in either chart.
On each edge use the common density times its calibrated mixed
potential. These data pass all the tests. The count follows from
the elementary edge bound for connected graphs.
\end{proof}

\section{Fewer transfers and stability of the free test}\label{sec:nine}

Using more directions reduces the total number of transfers.
At calibration we can determine the sharp number for a test of
the first derivatives. We also give a local error bound.

\subsection{An explicit design}

Take the nine covectors given by the rows of
\begin{equation}\label{eq:design}
 \begin{pmatrix}
  5&-1&-4& 5\\
 -3&-5& 1& 2\\
  5&-3& 5& 5\\
  2&-1& 3& 1\\
 -2&-3& 5& 0\\
  0&-2& 2&-4\\
 -5&-2&-5&-3\\
 -4& 4&-5& 1\\
  1& 0&-2& 4
 \end{pmatrix},\qquad
  \big(\eta^{-1}[q_i]\big)_{i=1}^9=
  \begin{pmatrix}17\\21\\34\\7\\30\\24\\13\\26\\19\end{pmatrix}.
\end{equation}
A common positive rescaling is allowed. The relevant conditions at
$\eta$ are as follows.
\begin{enumerate}
\item All squared lengths are positive and distinct. Any four rows
are independent and every triple has nonsingular Lorentzian Gram
matrix.
\item The nine symmetric squares $q_iq_i^t$ are independent. Any
eight of the eight-component columns $\binom{q_i}{s_i q_i}$ are
independent, where the notation denotes vertical concatenation
and $s_i=\eta^{-1}[q_i]$.
\end{enumerate}
All these tests use integer arithmetic. They can also be realized
by a generic choice in any open spacelike region. For the last
condition a linear relation on the evaluation functions would be
the polynomial identity
$x\cdot q+\eta^{-1}[q]\,y\cdot q=0$ on an open set. The two
degrees give $x=y=0$. The squares span by the same polynomial
argument. Each bad minor condition is therefore a proper algebraic
condition, and a finite union can be avoided. All these
conditions persist for $g,\G$ near $\eta$.

The next interpolation fact belongs to the symmetric quadratic
inverse eigenvalue problem. For freely prescribed eigenpairs the
generic cutoff of Cai et al.\ \cite{CKLX} already gives eight
in dimension four. See also the orthogonality and reconstruction
formulas of Lin, Dong and Chu \cite{LDC}. Here the eigenvalues
are constrained by $s_i=g^{-1}[q_i]$. We give the short argument
for this design to make the exact rank conditions explicit.

\begin{lemma}[Symmetric quadratic interpolation]\label{lem:interp}
Keep any eight of these rows and write $s_i=g^{-1}[q_i]$.
Let $K(x)=K_0+xK_1+x^2K_2$ with symmetric $4\times4$ matrices.
If $K(s_i)q_i=0$ on the eight rows, then $K=0$.
\end{lemma}
\begin{proof}
For $i\ne j$, apply the scalar quadratic $q_i^tK(x)q_j$ at
$s_i$ and $s_j$. Its constant term equals $s_i s_j$ times its
quadratic coefficient. Hence the form
$W=\diag(K_0,-K_2)$ is diagonal in the basis
$v_i=\binom{q_i}{s_i q_i}$. If its nullity is $k$, exactly $k$
of those basis vectors span the kernel. Thus both $K_0$ and
$K_2$ have nullity at least $\min(k,4)$. This is impossible
for $0<k<8$.

If $W$ is invertible, writing $w_i=v_i^tWv_i$ gives
$W^{-1}=\sum_i v_i v_i^t/w_i$. Its off-diagonal block is zero,
so $\sum_i s_i q_i q_i^t/w_i=0$, contradicting independence.
Therefore $W=0$. Now $K_1q_i=0$ for a spanning family.
\end{proof}

\begin{theorem}[Eight transfers]\label{thm:nine}
Theorems~\ref{thm:free} and \ref{thm:main} remain true with
\eqref{eq:six} replaced by \emph{any eight} rows of
\eqref{eq:design}. Thus one missing transfer among the nine is
harmless.
\end{theorem}
\begin{proof}
Fix eight rows. Use the notation of Section~\ref{sec:two}.
Temporarily set aside a row if $D_i(1)=0$. There is at most one
since the $s_i$ are distinct. On the remaining regular rows write
\[
           x_i=\frac{s_i}{a-s_i(1+f[g])}.
\]
The resulting numbers are distinct. The first kernel is the graph
$P+x_i f[P]g$ on $E_i$. Thus
\begin{equation}\label{eq:one}
         LP+x_i f[P] Lg \ \in\ E_i+\R\G \qquad(P\in E_i).
\end{equation}

\emph{Recovering the form of $L$.}
When $f=0$ this gives \eqref{eq:L} on using six regular rows. Suppose $f\ne0$.
Fix a regular $i$ with $f|_{E_i}\ne0$. Among the other regular
rows at most three lie in the kernel of $y\mapsto f[q_i\odot y]$.
Thus at least three regular $j\ne i$ have $f[P_{ij}]\ne0$.
Subtracting \eqref{eq:one}
for $i$ and $j$ gives
$Lg\in E_i+E_j+\R\G$. On $\ker q_i\cap\ker q_j$ the form $Lg$
is proportional to $\G$. The proportionality constants for fixed
$i$ agree, since the common kernel of any triple is a non-null
line for $\G$. This follows from the triple Gram condition.
On $\ker q_i$ the difference from this multiple of $\G$ thus
vanishes on at least three distinct hyperplanes. A quadratic
polynomial divisible by three distinct linear factors is zero.
It follows that $Lg\in E_i+\R\G$.

There are at least four such regular $i$, so $Lg=\delta\G$ by
Lemma~\ref{lem:six}. Return to \eqref{eq:one} to obtain
$LE_i\subset E_i+\R\G$ on at least seven rows and hence \eqref{eq:L}.

\emph{Scalar equations.}
For $f=0$ these read $(b-t_i)l[P]-t_i j[P]=0$ on $E_i$.
A functional $M$ on $\Sy$ vanishes on $E_i$ exactly when its
symmetric matrix satisfies $M q_i=0$. On $P_{ij}$ for two regular rows, subtract the two
equations. Since $t_i\ne t_j$, first $l+j$ and then $l$ vanish
on all such products. Five regular rows already give a basis.

If $f\ne0$, restore any row set aside. Equation~\eqref{eq:poly}
at $r=1$ holds on \emph{all eight} by \eqref{eq:incl}, even if
$T_i(1)E_i=0$. If $\lambda\ne0$, then
$\lambda g=(\delta-l[g])\G$, so $\G=\mu g$ with
$\mu=\lambda/(\delta-l[g])$. Now $t_i=s_i/\mu$.
The left side of \eqref{eq:poly} is a quadratic in $s_i$ with functional
coefficients evaluated on $P$. By Lemma~\ref{lem:interp} every
coefficient vanishes. We recover $l=0$, $K=0$ and
\eqref{eq:linear}, giving exactly the alternatives of
Section~\ref{sec:two}.

Finally if $f\ne0$ and $\lambda=0$, then $\delta=l[g]$.
Equation~\eqref{eq:poly} is now a homogeneous linear system in
$(l,j)$, with coefficients depending continuously on $g,\G,f$.
At $g=\G=\eta$, for \emph{any} $f$, the interpolation lemma
sets its constant coefficient $ab\,l$ to zero. Then $\delta=0$
and its linear coefficient gives $j=0$. The system therefore
has full column rank at $(\eta,\eta,f(\eta))$. Full rank persists
locally, simultaneously for all nine possible subsets. This
argument tests the coefficient matrix with $\delta=l[g]$ even
if the actual slope at calibration is nonzero. We again have
$l=j=0$. Integration is now identical to the proof of
Theorem~\ref{thm:free}.
\end{proof}

\subsection{Why seven transfers can fail at calibration}

At one setting the unknown first derivatives are the linear maps
$L,f,j$. Suppose $g=\G=\eta$ and $a\ne b$. The pointwise conclusion
to test, for $L\ne0$, is that $L$ is scalar and $f=j=0$.
The slope is still unknown. The values of the two metrics at
calibration have already been fixed.

\begin{theorem}[Sharp pointwise count]\label{thm:seven}
At calibration, for unequal positive masses and $L\ne0$, eight
fixed transfers suffice to force the pointwise conclusion from
\eqref{eq:test}. No seven fixed spacelike transfers suffice.
The failure persists arbitrarily close to any
$(L,f,j)=(c_*\Id,0,0)$ with $c_*\ne0$.
\end{theorem}
\begin{proof}
For sufficiency use the proof of Theorem~\ref{thm:nine} at
$g=\G=\eta$. The scalar conclusion for $L$ holds before any
integration. If $f\ne0$, the nonzero slope would give
$1=\mu=a/b$, which is impossible. Thus $f=j=0$.

For necessity prescribe up to seven covectors $q_i$ and keep
$g=\G=\eta$. Look for
$L=c_*\Id+\eta\otimes l$, so $\delta=c_*+l[\eta]$.
Associate to $(l,f,j)$ the quadratic polynomial with functional
coefficients
\begin{equation}\label{eq:obstruct}
 \begin{split}
 \mathcal P(x)={}&(a-x(1+f[\eta]))\big((b-x)l-xj\big)\\
              &+x\big((b-x)(c_*+l[\eta])-xj[\eta]\big)f .
 \end{split}
\end{equation}
At zero the differential is
$(a-x)(b-x)l+c_*x(b-x)f-x(a-x)j$. Evaluation at $0,a,b$
proves it is invertible between two spaces of dimension thirty.
The inverse function theorem realizes every sufficiently small
polynomial by small $(l,f,j)$.

In fact, a small nonzero polynomial with
$\mathcal P(s_i)|_{E_i}=0$ can be chosen explicitly. The at most
seven homogeneous equations
\[
                    q_i^t(v+s_i w)=0
\]
in the eight components of $v,w$ have a nonzero solution. Use the
matrix polynomial $\mathcal P(x)=\epsilon(v+xw)(v+xw)^t$, acting
by contraction, with $\epsilon$ small and nonzero. The resulting
data violate the conclusion, since $\eta\otimes l$ can be scalar
only if $l=0$. They are realized by affine functions $\G,F_1,F_2$
in the chart with the prescribed calibration and $L$ invertible.

To check the actual rank test, if $s_i\ne a$ choose the data so
small that $D_i(1)\ne0$. The first kernel is then the graph used
in \eqref{eq:one}, its image lies in $E_i+\R\eta$, and
\eqref{eq:obstruct} is precisely the remaining scalar equation
after clearing the denominator. The same argument works if
$s_i=a$ but $f[\eta]\ne0$. Finally, if $s_i=a$ and $f[\eta]=0$,
the condition reduces to
\[
    a\big((b-a)(c_*+l[\eta])-a j[\eta]\big)f|_{E_i}=0 .
\]
The scalar factor stays nonzero, so $f|_{E_i}=0$. The first kernel
is all of $E_i+\R\eta$. Its image by $L$ stays in this space, where
the second probe imposes at most one scalar condition. The
intersection has dimension at least four here as well.
\end{proof}

The same obstruction applies to any finite list with
$\binom{q_i}{s_i q_i}$ failing to span $\R^8$. This explains the
lifted vectors in Lemma~\ref{lem:interp}. It is a lower bound for
the pass conditions at a single setting.
The counterexamples prescribe first derivatives there. We have not
asserted that they pass the seven tests throughout a neighborhood,
or that access to the individual kernel entries is equivalent to
access to their common dimension.

\paragraph{Constructing an indistinguishable first derivative.}
The local inversion in \eqref{eq:obstruct} requires only a two by
two solve. Put $l=\mathcal P(0)/(ab)$,
$P=\mathcal P(a)/a$ and $Q=\mathcal P(b)/b$. Contraction with
$\eta$ gives $u=f[\eta]=P[\eta]/((b-a)c_*)$ and
$v=j[\eta]=Q[\eta]/(b-a)$. Then solve
\begin{equation}\label{eq:recover}
 \begin{pmatrix}
  (b-a)(c_*+l[\eta])-av & au\\
   -bv & b-a+bu
 \end{pmatrix}
 \binom{f}{j}
 =
 \binom{P+(b-a)u\,l}{Q}.
\end{equation}
The determinant at zero is $(b-a)^2 c_*$. These equations are
the evaluations at $a,b$, so together with the value at zero they
recover the polynomial. The accompanying code constructs rational
examples including one with $a$ equal to a sampled squared length.

\subsection{Which sets of eight work?}

\begin{corollary}[Design criterion at calibration]\label{cor:design}
Under the mass and response assumptions of Theorem~\ref{thm:seven},
take eight spacelike $q_i$ of distinct squared lengths $s_i$,
any four independent, with nonsingular Gram matrices for triples.
The tests force the pointwise conclusion if and only if
\begin{enumerate}
\item the eight $v_i=(q_i^t,s_iq_i^t)^t$ form a basis of $\R^8$,
\item the eight matrices $q_iq_i^t$ are linearly independent.
\end{enumerate}
\end{corollary}
\begin{proof}
Sufficiency follows from the proof for any eight rows in
Theorem~\ref{thm:nine}, which used just these properties.
Conversely any nonzero symmetric quadratic matrix polynomial
$K$ with $K(s_i)q_i=0$ gives an exact obstruction. Scale $K$
by a sufficiently small factor in \eqref{eq:obstruct}. The
verification of the actual ranks in Theorem~\ref{thm:seven}
is row by row, including the exceptional value $s_i=a$.
Failure of the first condition already produces such a polynomial.

Suppose the first condition holds and
$\sum_i d_i q_iq_i^t=0$ is a nontrivial real dependence.
All its coefficients are nonzero. Indeed on a support of size $r$
the row space of the matrix of columns $q_i$ is totally isotropic
for the nonsingular diagonal form with entries $d_i$.
Thus $2\min(4,r)\le r$. Define the invertible matrix $W$ by
\[
                 W^{-1}=\sum_i(d_i/s_i)v_iv_i^t .
\]
Its inverse is block diagonal by the dependence, hence
$W=\diag(K_0,-K_2)$, and $v_i^tWv_j=0$ for $i\ne j$.
Put $Q=[q_i]$ and let $Y$ have columns
$-K_0q_i/s_i-s_i K_2q_i$. Then $Q^tY$ is symmetric by
$q_i^tK_0q_j=s_i s_j q_i^tK_2q_j$ for $i\ne j$.
It follows that $Y$ kills $\ker Q$, since $Q^t$ is injective.
Thus $Y=K_1Q$ for a symmetric $K_1$ by surjectivity of $Q$.
This gives the required nonzero polynomial.
\end{proof}

For example take $q_i=(1,t,t^2,t^3)^t$ for $t=4,\ldots,11$.
These meet the hypotheses on lengths, quadruples and triples.
The lifted columns have rank eight but the squares have rank
seven since their entries span the monomials of degrees zero
through six. The accompanying script checks these ranks over
the rationals and constructs the obstructing polynomial.

\subsection{A stability estimate in the control chart}\label{sec:stability}

We specify the units of measurement so that the estimate includes
$s_i=a$ and $t_i=b$. Use the Frobenius inner product on $\Sy$ and
let $\pi_i$ project orthogonally onto $E_i^\perp$. Define
\[
 r_i^G(H)=\frac{\langle\pi_i H,\pi_i G\rangle}{\|\pi_i G\|^2},
 \qquad Q_i^G H=\pi_i H-r_i^G(H)\pi_i G .
\]
Here $\pi_i G\ne0$ since $G$ has rank four. For $s=G^{-1}[q_i]$
write
\begin{equation}\label{eq:rows}
 \begin{split}
 T_i(G,H,\tau,d_0)&=\big(Q_i^G H,\ (d_0-s)r_i^G(H)-s\tau\big),\\
 A_i h&=\big(T_i(g,h,f[h],a),\ T_i(\G,Lh,j[h],b)\big).
 \end{split}
\end{equation}
Each probe has five independent tensor coordinates and one scalar.
By Lemma~\ref{lem:shell} these are equivalent to the wave rows.
Indeed as functions of $(H,\tau)$ the rows have the same kernel,
and any output $(Q,z)$ is attained at $(H,\tau)=(Q,-z/s)$.
Thus six independent wave rows and these coordinates differ by an
invertible change of units before composition with the controls.
For a map with ten input coordinates, $\sigma_7$ is its seventh
largest singular value.

\begin{theorem}[Local stability for unequal masses]\label{thm:stable}
Fix any eight rows of \eqref{eq:design}, $a\ne b$ and $c_*\ne0$.
In a neighborhood of $(g,\G,L,f,j)=(\eta,\eta,c_*\Id,0,0)$,
\begin{equation}\label{eq:distance}
 \boxed{\quad \|N\|+\|f\|+\|j\|
       \le C_* \max_i \sigma_7(A_i),\qquad
       N=L-\lambda\Id,\quad \lambda=\tfrac1{10}\tr L .\quad}
\end{equation}
Use Euclidean coefficient norms in orthonormal bases. At the
base point let $\Pi_i$ project onto the orthogonal complement of
the range of $A_i$. Define
\[
 \gamma=\min_{\substack{\tr N=0\\\|N\|+\|f\|+\|j\|=1}}
       \max_i\left\|\Pi_i D_{(L,f,j)} A_i[N,f,j]|_{E_i}\right\|_{\rm op}.
\]
Then $\gamma>0$ and the infimum of admissible local constants
$C_*$ over shrinking neighborhoods is $1/\gamma$.
\end{theorem}
\begin{proof}
At the base point $\ker A_i=E_i$. The two tensor rows leave
just $E_i+\R\eta$, and at least one of $a-s_i,c_*(b-s_i)$
is nonzero. Split the domain as $E_i^\perp\oplus E_i$ and
write $A_i=[Z_i,B_i']$. The first block stays injective. Let
$Z_i^\dagger=(Z_i^tZ_i)^{-1}Z_i^t$ and put
$R_i=(I-Z_iZ_i^\dagger)B_i'$. Right multiplication by
\[
 \begin{pmatrix}I&-Z_i^\dagger B_i'\\0&I\end{pmatrix}
\]
gives $[Z_i,R_i]$ with orthogonal ranges. The multiplier and its
inverse tend to the identity. The smallest singular value of $Z_i$
stays bounded below while $R_i$ tends to zero. The singular value
minimax principle therefore gives
$\sigma_7(A_i)=(1+o(1))\|R_i\|_{\rm op}$ uniformly in the rows.

For every nearby $g,\G,\lambda$, all $R_i$ vanish at $(N,f,j)=0$.
At the base point their derivatives are precisely the maps in
the formula for $\gamma$ since $B_i'=0$. Such a derivative
vanishes if and only if for each $P\in E_i$ the output variation
can be canceled by varying the input. The first tensor row forces
this input correction to be $-\alpha\eta$ modulo $E_i$. Thus,
writing $s=s_i$ at calibration, we need
\[
 Q_i^\eta NP=0,\qquad (a-s)\alpha=-s f[P],\qquad
 c_*(b-s)\alpha=(b-s)r_i^\eta(NP)-s j[P].
\]
If these hold on all eight rows, Lemma~\ref{lem:six} gives
$N=\beta\Id+\eta\otimes l$. Eliminating $\alpha$ without division
gives on $E_i$
\[
     (a-s)(b-s)l+c_*s(b-s)f-s(a-s)j=0 .
\]
By Lemma~\ref{lem:interp} this is a polynomial identity.
Evaluation at $0,a,b$ gives $l=f=j=0$, and trace zero gives
$N=0$. Compactness now yields $\gamma>0$.

Integrate the derivative from zero in the variables $(N,f,j)$
at fixed $g,\G,\lambda$. Continuity gives a uniform error of
$o(\|N\|+\|f\|+\|j\|)$ relative to the base linearization, as
all parameters tend to the base point. This proves the bound for
any $C_*>1/\gamma$ on a sufficiently small neighborhood. Along a
minimizing unit direction with $g=\G=\eta,\lambda=c_*$ fixed,
the ratio tends to $1/\gamma$. These first derivatives are
realizable by affine coefficient maps in the chart.
\end{proof}

The constant depends on the chart, design, masses and reference
slope. Errors in the original wave amplitudes require the
conditioning of the wave bases and of the control chart as well.

\begin{corollary}[One slope on a box]\label{cor:box}
Assume the hypotheses of Theorem~\ref{thm:stable} throughout a cube
$g=\eta+x$, $\|x\|_\infty\le r$, in orthonormal control coordinates.
If the maximum defect there is $\epsilon$, one constant $c$ satisfies
\[
 \sup_{\|x\|_\infty\le r}
 \big(\|\G(\eta+x)-\eta-cx\|_\infty+
                    |F_1(\eta+x)|+|F_2(\eta+x)|\big)
                   \le 20 C_* r\epsilon .
\]
\end{corollary}
\begin{proof}
Write $Y(x)=\G(\eta+x)-\eta$, $y_i(t)=Y_i(te_i)$ and
$c_i=(y_i(r)-y_i(-r))/(2r)$. Set $\delta=C_*\epsilon$.
Off-diagonal derivatives in each row have Euclidean norm at most
$\delta$ and $|\pa_iY_i-\pa_jY_j|\le2\delta$. Thus
$|Y_i(x)-y_i(x_i)|\le3r\delta$. Integrate the diagonal difference
over the coordinate rectangle $[0,t]\times[-r,r]$ in axes $i,j$,
with signed integration if $t<0$. Divide by $2r$. Replacing the two
$i$-boundary values by $y_i(t),y_i(0)$ costs at most $2r\delta$,
and replacing the two $j$-boundary values by $y_j(\pm r)$ costs at
most $r\delta$. Hence $|y_i(t)-c_jt|\le5r\delta$ for $i\ne j$.
In particular $|c_i-c_j|\le5\delta$. Take $c=c_1$. We obtain
$13r\delta$ as a uniform component bound. The two volume corrections
together cost at most $\sqrt{10}\,r\delta$ by integrating from
calibration and using \eqref{eq:distance}.
\end{proof}

\section{A converse on varying backgrounds}\label{sec:local}

Once the ordinary metric actions have been identified, the formulas
extend pointwise to variable controls since the coefficients contain
no derivatives of $z$. A displacement $\delta g=\Lie_X g$ with
$\delta\phi_a=X\cdot\pa\phi_a$ varies the total density by a
divergence. The next result addresses a stronger converse question.
It assumes a common local differential compensation on all test
fields. This is separate from on-shell invisibility.

Let a connected smooth spacetime carry a smooth Lorentzian metric
$g$. Write $d$ for its volume density and in local coordinates set
\[
 L_g=-d^{-1}\pa_\mu(dg^{\mu\nu}\pa_\nu),\qquad
             P_a=d(L_g+m_a^2).
\]
The operators $P_a$ map functions to densities. The formal adjoint
$K^*$ is defined by the pairing of functions with densities.

\begin{theorem}[Common differential compensation]\label{thm:local}
Let $m_1^2\ne m_2^2$. Suppose a real linear differential operator
$K$ of finite order with smooth coefficients vanishes on a nonempty
open set. For a smooth metric variation suppose
\begin{equation}\label{eq:operator}
           \delta P_a+K^*P_a+P_a K=0,\qquad a=1,2 .
\end{equation}
Then $K=X^\mu\pa_\mu$ and $\delta g=\Lie_Xg$. Conversely every
such vector field vanishing on a nonempty open set gives a solution.
No completeness or global hyperbolicity assumption is needed.
\end{theorem}
\begin{proof}
Subtract the mass equations and then remove their common density
factor. The resulting identities are
\[
              \delta d+K^*d+dK=0,\qquad
                    \delta L_g+[L_g,K]=0 .
\]
If the order of $K$ is $r\ge2$, its homogeneous principal symbol
is constant along the geodesic Hamilton flow. Indeed the term of
order $r+1$ in the commutator is the Poisson bracket of the two
principal symbols up to a nonzero convention factor, whereas
$\delta L_g$ has order at most two. This is the polynomial first
integral associated with the Killing tensor equation
\cite{GL}.

In a convex normal neighborhood meeting the open zero set of the
symbol, fix any point $x$. Initial covectors of geodesic segments
from $x$ ending in that open set contain a nonempty open subset
of the fiber, by the exponential map. The symbol at $x$ vanishes
there and hence identically by polynomiality. The union of the
open sets of vanishing is therefore closed as well as open. By
connectedness the top symbol is zero everywhere. Repeat until
$K=X^\mu\pa_\mu+b$.

In the second identity the principal coefficients give
$\delta g^{-1}=\Lie_Xg^{-1}$, hence $\delta g=\Lie_Xg$.
Consequently $\delta d=\pa_\mu(dX^\mu)$. In the first identity
$K^*d+dK$ is multiplication by $-\pa_\mu(dX^\mu)+2bd$.
This forces $b=0$. The converse follows by differentiating the
joint change of fields and metric in the action.
\end{proof}

One mass would leave extra changes of the fields. In a coordinate
ball identify densities with their coordinate coefficients and
write $P$ for the single formally self-adjoint Hessian there.
Choose a nonzero compactly supported first-order operator
$J=Y^\mu\pa_\mu+(\pa_\mu Y^\mu)/2$ with $J^*=-J$. Then $K=JP$,
extended by zero, has order three and satisfies $K^*P+PK=0$
at $\delta g=0$. This example concerns identities on test fields
and is distinct from the volume ambiguity of Example~\ref{ex:quartic}.

\section{Scope of the reconstruction}

\paragraph{What the rank test identifies.}
A known mass and the entire shell at one setting already determine
the metric there, by homogeneity of $G^{-1}(k,k)$ on an open timelike
cone. Even at calibration, where the two metrics coincide, their
derivatives can disagree. Section~\ref{sec:nine} counts transfers
for a test of those derivatives. It leaves the cost of locating the
shells and preparing the waves open.

\paragraph{Physical assumptions.}
Both experiments require independent scalar Cauchy data and a
family of homogeneous settings. The first requires free kernels
resolved by transfer and the response as a mixed interaction is
turned on. The second requires the invisible changes of one free
field and the exact work at a fixed interaction strength. Given
the first metric chart and $f$, Theorem~\ref{thm:steer} supplies
a single direction rule for the fixed-coupling test. The test of the
coupled action still quantifies over local solutions. Agreement
of speeds or a single scattering cross section does not supply
these data. The surviving $F$ in Example~\ref{ex:quartic} describes
freedom under the vanishing tests. It can affect individual
nonzero work amplitudes, as the measurement of $f$ in
Section~\ref{sec:sixwork} illustrates.

The pointwise assumption in \eqref{eq:action} is material. For
example, a term proportional to $R(g)^2\phi_1^2$ has zero value and
zero first variation at every constant metric. Its coefficient is
undetermined by all of the homogeneous experiments here. The
controls also have no equation of motion in this paper. Establishing
a dynamical law for the recovered metric or deriving the allowed
operations from microscopic matter would require additional input.

\paragraph{What is equivalent.}
Under the normalized hypotheses of Theorem~\ref{thm:steer},
one projected identity at each setting, conservation of the
full tensor \eqref{eq:ward}, and zero work for all the invisible
changes of the first probe select exactly the same coefficient
families. This equivalence is a statement about a neighborhood
of settings. It need not hold between individual readings at a
single setting. If the split of the second mass and potential is left
unspecified at a fixed coupling, the appropriate
conclusion is Theorem~\ref{thm:ambiguity}.

\appendix
\section{A second proof using the linearized coupled equations}\label{app:one}

We give an independent route from the four fixed directions to
the conclusion in the original mixed case \eqref{eq:axes}.
Lemma~\ref{lem:ward} gives zero work for every generated $h(Y)$.
Here we first recover the full free rank condition from small data.
This proof checks explicitly what happens to a quadratic mixing
term at the vacuum.

Small data do not simply turn off the interaction. A nonzero
$V_{12}(g,0)$ couples even the linearized fields. We use the
degree of the polarized work to recover a free identity despite
this coupling.

\begin{lemma}[Two coupled shells]\label{lem:two}
Let $s(k)=g^{-1}[k]$ and $t(k)=\G^{-1}[k]$ at a constant
setting, and let $\rho^2>0$. Put
\[
 P(k)=(s(k)+m_1^2)(t(k)+m_2^2)-\rho^2,\qquad
 w=(k+k')/2,\quad q=k-k'.
\]
If a polynomial $Q(w,q)$, even and of degree at most two in $w$,
vanishes whenever $P(k)=P(k')=0$ over $\C$, then $Q=0$.
\end{lemma}

\begin{proof}
First suppose $s,t$ are not proportional. The top term $st$
is square-free since the two nonsingular quadrics of rank four
are distinct irreducibles over $\C$. Hence $P$ is square-free.
We first show, in the \emph{independent} variables $k,k'$, that
$Q$ belongs to the ideal $(P(k),P(k'))$. Divide successively in
$k_0,k'_0$. The leading coefficients are nonzero constants, so
the remainder is polynomial and has degree at most three in each
of these variables. For generic spatial components each quartic
has four distinct complex roots. Indeed square-freeness persists
over the spatial rational function field by Gauss's lemma, and
the characteristic is zero. The remainder vanishes on the
$4\times4$ grid of roots, hence identically by interpolation and
polynomiality in the spatial components.

Now fix $q\ne0$. Replace the two generators by their sum and
difference. Up to nonzero factors their highest homogeneous
parts in $w$ are
\[
 F_4=s(w)t(w),\qquad
 G_3=s(w)t(w,q)+t(w)s(w,q),
\]
where the two-argument forms are the associated bilinear forms.
They are coprime since neither linear factor $s(w,q),t(w,q)$
vanishes identically. Every nonzero member of the ideal has
degree at least three. Indeed let $F,G$ be the full sum and
difference, normalized to the indicated leading parts. If the
highest terms in $AF+BG$ cancel, then $A_{\rm top}=H G_3$ and
$B_{\rm top}=-H F_4$ by coprimality. Subtract $H(G,-F)$ from
$(A,B)$ and repeat, strictly reducing the maximum product degree.
This proves the assertion, so $Q$ vanishes for every such $q$.

If $t=\beta s$, then $\beta>0$ and the characteristic equation
is $s=r_1$ or $s=r_2$, with distinct roots since the discriminant
is $(m_2^2-\beta m_1^2)^2+4\beta\rho^2$. For generic spacelike
$q$, pairs from the same shell give
\[
 s(w,q)=0,\qquad s(w)=r_i-s(q)/4,\qquad i=1,2.
\]
These are two distinct nonzero levels of a nondegenerate form
on the hyperplane. On each non-null line in it, evaluate the
constant plus quadratic at the two squared radii, allowing
complex scaling. Both coefficients vanish. Thus
$Q=s(w,q)L(w)$ for a homogeneous linear $L$ at this $q$.
Mixed pairs impose
\[
 s(w,q)=(r_1-r_2)/2,\qquad
 s(w)=(r_1+r_2)/2-s(q)/4 .
\]
For generic $q$ this quadric spans the indicated affine hyperplane.
Indeed after translation along $q$ it contains opposite multiples
of a basis of $q^\perp$ over $\C$. The offset is nonzero, so
$L=0$. Polynomiality in $q$ finishes the proof.
\end{proof}

\begin{proposition}\label{prop:fixed}
Zero work for every generated $h(Y)$ at the fixed coupling
on all local solutions implies \eqref{eq:test} at every common
spacelike transfer at the same setting.
\end{proposition}
\begin{proof}
Take $h$ generated by any compact $Y$ in \eqref{eq:generate} for
the first field. Scale both Cauchy data by a real parameter $v$.
The order $v^2$ coefficient of the work is the control variation
of the quadratic action
\[
             S_1+S_2-\int\mu\phi_1\phi_2\,\dd^4x,\qquad
                 \mu=\kappa V_{12}(g,0)
\]
on arbitrary solutions of its linear equations. This follows by
smooth dependence and the axes condition, which kills every other
Taylor term of degree at most two, also after control differentiation.
Put $\mathcal D_i=\Box_i-m_i^2$. The equations read
$B_i\mathcal D_i\phi_i=\mu\phi_{3-i}$.
If $\mu=0$, set $\phi_1=0$. The second free work vanishes even
when $D\mu[h]\ne0$.

Suppose $\mu\ne0$ and write $\varphi=\phi_2$. The linear system is
equivalent to
\[
 (\mathcal D_1\mathcal D_2-\rho^2)\varphi=0,\qquad
 \rho^2=\frac{\mu^2}{B_1B_2},\qquad
 \phi_1=\frac{B_2}{\mu}\mathcal D_2\varphi .
\]
The free compensator in \eqref{eq:generate} is
$K_1=X^\nu\pa_\nu-r$ with $r=af[J]/2$. Add this field variation
to the quadratic work. Its contribution to the total action is
zero on the linear system. It cancels the first free work, and
integration by parts gives
\[
 -\int\big(\mu\varphi K_1\phi_1+D\mu[h]\phi_1\varphi\big)\dd^4x
   =\int\mu\phi_1 K_2\varphi\,\dd^4x,\qquad
 K_2=X^\nu\pa_\nu+\pa_\nu X^\nu+r-D\log|\mu|[h].
\]
By the second equation the right side is the field variation
of $S_2$. We have proved
\begin{equation}\label{eq:liftwork}
       \delta_h S_2[\varphi]+\delta_{K_2\varphi}S_2[\varphi]=0
\end{equation}
on the fourth-order equation. Here $\delta_{K_2\varphi}$ denotes variation of the field alone.

We claim \eqref{eq:liftwork} for arbitrary smooth $\varphi$.
In the integrated expression the transport term $X^\nu\pa_\nu$
differentiating a gradient square is removed by integration by
parts. Cross terms $\varphi\pa_\nu\varphi$ are removed likewise.
What remains has the form
\[
 \int \left(H^{\lambda\nu}(Y)\pa_\lambda\varphi\pa_\nu\varphi
                   +b(Y)\varphi^2\right)\dd^4x ,
\]
with $H$ symmetric and all coefficients constant-coefficient
linear differential expressions in $Y$. Polarize in $\varphi$
and use $e^{-\ii k\cdot x},e^{\ii k'\cdot x}$ with
$P(k)=P(k')=0$ from Lemma~\ref{lem:two}. Complex roots are
legitimate here. Real and imaginary parts solve the real linear
system after recovering $\phi_1$, and their data can be cut off
outside the domain needed for the experiment. Move every derivative
off $Y$. For each component of $Y$ the integrand coefficient
is the common exponential times a polynomial $Q(w,q)$.
The products of covectors occur symmetrically as
$w_\lambda w_\nu-q_\lambda q_\nu/4$, while derivatives moved
off $Y$ contribute only $q$. Arbitrary compact $Y$ forces each
such polynomial to vanish on all pairs of roots.
Lemma~\ref{lem:two} makes it identically zero. These polynomials
are the full symbols of the polarized bilinear differential
expressions, so the identity holds off shell as claimed.

In particular on a free solution of probe two the field variation
vanishes, leaving zero control work. Thus all the generated $h$
are common invisible. By Corollary~\ref{cor:generate} their
Fourier values supply four independent directions on a dense
open set of spacelike transfers. The rank condition persists by
continuity, using the local wave bases in Lemma~\ref{lem:shell}.
\end{proof}

We now have the free classification of Theorem~\ref{thm:free}.
It remains to check the interaction using only the generated
changes. At calibration take the frame and $C$ of
Proposition~\ref{prop:sixwork}, and set
$Y^\rho=C^{\nu\rho}\pa_\nu\psi$ for a bump radial in the same
plane. Then $f[\Lie_Y\eta]=0$. In \eqref{eq:generate} the
displacement $X$ is now obtained from $(a+\ell\Box)\psi$ in
place of $\psi$ in \eqref{eq:sixwork}. Write
\[
       J_\phi=\pa_1\phi_1\pa_2\phi_2-\pa_2\phi_1\pa_1\phi_2 .
\]
If $c\ne1$, integration by parts and radial bumps concentrating
at zero give
\[
              (a+\ell\Box)(U_{12}(\phi)J_\phi)(0)=0
\]
for every local solution. Choose values with $U_{12}\ne0$.
For $\ell=0$ prescribe $J_\phi(0)\ne0$. For $\ell\ne0$ take
both gradients zero and prescribe the only nonzero spatial
second derivatives, up to symmetry, to be
$\pa_1\pa_3\phi_1=\pa_2\pa_3\phi_2=1$. Set all space-time
mixed derivatives to zero. The equations fix the two pure time
derivatives as in Section~\ref{sec:equal}. Then $J_\phi$ and its
gradient vanish, while $\Box J_\phi=2$ at zero, again a
contradiction. Thus $c=1$.

For equal masses Section~\ref{sec:equal} used only generated
changes for necessity. Otherwise $F_1=F_2=0$, so both compensators
are transport by $(a+\Box)Y$. Equation~\eqref{eq:AB} still applies
with $A=B=DW$. The Hessian argument forces $DW=0$, giving $V=dU$.
This finishes the independent argument.\hfill$\square$

\paragraph{Data and reproducibility.}
The Python~3 script \texttt{RD06\_Checks\_v3.py} uses NumPy and
SymPy to check the bracket rank, kinetic and density identities,
quadratic ambiguity, designs, seven-transfer examples, signed
rotation identity, coupled dispersion relations, forced oscillators,
polarized wave pairs and the differential in
Theorem~\ref{thm:stable}. No experimental data are used.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\clearpage
\begingroup
\fontsize{9.45pt}{11.25pt}\selectfont

\endgroup

\begin{thebibliography}{99}
\rightskip=0pt plus 1.5em
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\setlength{\itemsep}{2pt plus .4pt minus .4pt}
\bibitem{RD}
Y.~Li, \emph{Relational Dynamics and the Emergence of Physical Structure},
second, expanded edition w002, 1 January 2027,
\href{https://liyc-math.github.io/unification.html}{project page}.
Vol.~14, S10,
\href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-14.pdf\#page=1299}{\S\S558--562, P680--P683, volume pages 1299--1309}.
See also technical note S10.36, pp.~1761--1762.

\bibitem{Drum}
I.~T.~Drummond,
\href{https://doi.org/10.1103/PhysRevD.88.025009}{Quantum field theory in a multi-metric background},
\emph{Phys. Rev. D} \textbf{88}, 025009 (2013). \arx{1303.3126}.

\bibitem{DSSW}
M.~D\"ull, F.~P.~Schuller, N.~Stritzelberger and F.~Wolz,
\href{https://doi.org/10.1103/PhysRevD.97.084036}{Gravitational closure of matter field equations},
\emph{Phys. Rev. D} \textbf{97}, 084036 (2018). \arx{1611.08878}.

\bibitem{ACK}
O.~Aharony, A.~B.~Clark and A.~Karch,
\href{https://doi.org/10.1103/PhysRevD.74.086006}{The CFT/AdS correspondence, massive gravitons and a connectivity index conjecture},
\emph{Phys. Rev. D} \textbf{74}, 086006 (2006). \arx{hep-th/0608089}.

\bibitem{FV}
C.~J.~Fewster and R.~Verch,
\href{https://doi.org/10.1007/s00023-012-0166-z}{Dynamical locality of the free scalar field},
\emph{Ann. Henri Poincar\'e} \textbf{13}, 1675--1709 (2012). \arx{1109.6732}.

\bibitem{LOSU}
M.~Lassas, L.~Oksanen, P.~Stefanov and G.~Uhlmann,
\href{https://doi.org/10.1007/s00220-017-3029-0}{On the inverse problem of finding cosmic strings and other topological defects},
\emph{Commun. Math. Phys.} \textbf{357}, 569--595 (2018). \arx{1505.03123}.

\bibitem{SY}
P.~Stefanov and Y.~Yang,
\href{https://doi.org/10.2140/apde.2018.11.1381}{The inverse problem for the Dirichlet-to-Neumann map on Lorentzian manifolds},
\emph{Anal. PDE} \textbf{11}, 1381--1414 (2018). \arx{1607.08690}.

\bibitem{CKLX}
Y.-F.~Cai, Y.-C.~Kuo, W.-W.~Lin and S.-F.~Xu,
\href{https://doi.org/10.1016/j.laa.2008.04.015}{Solutions to a quadratic inverse eigenvalue problem},
\emph{Linear Algebra Appl.} \textbf{430}, 1590--1606 (2009).

\bibitem{LDC}
M.~M.~Lin, B.~Dong and M.~T.~Chu,
\href{https://doi.org/10.1088/0266-5611/26/6/065003}{Inverse mode problems for real and symmetric quadratic models},
\emph{Inverse Problems} \textbf{26}, 065003 (2010).

\bibitem{HLS}
M.~P.~Hertzberg, J.~A.~Litterer and M.~Sandora,
\href{https://doi.org/10.1103/PhysRevD.102.025023}{Symmetries from locality. II. Gravitation and Lorentz boosts},
\emph{Phys. Rev. D} \textbf{102}, 025023 (2020). \arx{2005.01744}.

\bibitem{FR}
M.~Forger and H.~R\"omer,
\href{https://doi.org/10.1016/j.aop.2003.08.011}{Currents and the energy-momentum tensor in classical field theory: A fresh look at an old problem},
\emph{Ann. Phys.} \textbf{309}, 306--389 (2004). \arx{hep-th/0307199}.

\bibitem{GOT}
J.~Gratus, Y.~N.~Obukhov and R.~W.~Tucker,
\href{https://doi.org/10.1016/j.aop.2012.07.006}{Conservation laws and stress-energy-momentum tensors for systems with background fields},
\emph{Ann. Phys.} \textbf{327}, 2560--2590 (2012). \arx{1206.6704}.

\bibitem{Anco}
S.~C.~Anco,
\href{https://doi.org/10.1007/978-1-4939-6969-2_5}{Generalization of Noether's theorem in modern form to non-variational partial differential equations},
\emph{Fields Inst. Commun.} \textbf{79}, 119--182 (2017). \arx{1605.08734}.

\bibitem{KNS}
I.~Kourkoulou, A.~Nicolis and G.~Sun,
\href{https://doi.org/10.1103/PhysRevD.106.125005}{An improved Noether's theorem for spacetime symmetries},
\emph{Phys. Rev. D} \textbf{106}, 125005 (2022). \arx{2201.11128}.

\bibitem{Wett}
C.~Wetterich,
\href{https://doi.org/10.1016/j.physletb.2012.04.053}{Universality of geometry},
\emph{Phys. Lett. B} \textbf{712}, 126--131 (2012). \arx{1203.5214}.

\bibitem{Weinberg}
S.~Weinberg,
\href{https://doi.org/10.1103/PhysRev.135.B1049}{Photons and gravitons in \emph{S}-matrix theory: Derivation of charge conservation and equality of gravitational and inertial mass},
\emph{Phys. Rev.} \textbf{135}, B1049--B1056 (1964).

\bibitem{HS}
M.~P.~Hertzberg and M.~Sandora,
\href{https://doi.org/10.1103/PhysRevD.96.084048}{Special relativity from soft gravitons},
\emph{Phys. Rev. D} \textbf{96}, 084048 (2017). \arx{1704.05071}.

\bibitem{BDGH}
N.~Boulanger, T.~Damour, L.~Gualtieri and M.~Henneaux,
\href{https://doi.org/10.1016/S0550-3213(00)00718-5}{Inconsistency of interacting, multi-graviton theories},
\emph{Nucl. Phys. B} \textbf{597}, 127--171 (2001). \arx{hep-th/0007220}.

\bibitem{FIO}
A.~Feizmohammadi, J.~Ilmavirta and L.~Oksanen,
\href{https://doi.org/10.1007/s12220-020-00409-y}{The light ray transform in stationary and static Lorentzian geometries},
\emph{J. Geom. Anal.} \textbf{31}, 3656--3682 (2021). \arx{1911.04834}.

\bibitem{CPV}
J.~C.~Criado and M.~P\'erez-Victoria,
\href{https://doi.org/10.1007/JHEP03(2019)038}{Field redefinitions in effective theories at higher orders},
\emph{J. High Energy Phys.} \textbf{03}, 038 (2019). \arx{1811.09413}.

\bibitem{BFV}
R.~Brunetti, K.~Fredenhagen and R.~Verch,
\href{https://doi.org/10.1007/s00220-003-0815-7}{The generally covariant locality principle: A new paradigm for local quantum physics},
\emph{Commun. Math. Phys.} \textbf{237}, 31--68 (2003). \arx{math-ph/0112041}.

\bibitem{LUW}
M.~Lassas, G.~Uhlmann and Y.~Wang,
\href{https://doi.org/10.1007/s00220-018-3135-7}{Inverse problems for semilinear wave equations on Lorentzian manifolds},
\emph{Commun. Math. Phys.} \textbf{360}, 555--609 (2018). \arx{1606.06261}.

\bibitem{GL}
A.~R.~Gover and T.~Leistner,
\href{https://doi.org/10.1007/s10231-018-0775-3}{Invariant prolongation of the Killing tensor equation},
\emph{Ann. Mat. Pura Appl.} \textbf{198}, 307--334 (2019).
\arx{1802.05866}.
\end{thebibliography}
\end{document}